\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Unitile: a finite, decisive tile-sliding game},pdfauthor={Mark Steere}}
\newcommand{\piece}[4]{\put(#1,-#2){{#3#4}}}
\newcommand{\justified}[5]{\put(#1,-#2){\hbox to #3bp{#4\spaceskip=2pt plus 1fil minus 1fil\relax #5}}}
\definecolor{shadeA}{rgb}{0.1255,0.4667,0.7059}
\definecolor{shadeB}{rgb}{0.8902,0.1059,0.1137}
\definecolor{shadeC}{rgb}{0,0.5882,0.2745}
\font\styleAFont=cmr17 at 17.2154bp
\newcommand{\styleA}{\styleAFont\color{black}}
\font\styleBFont=cmr12 at 11.9552bp
\newcommand{\styleB}{\styleBFont\color{black}}
\font\styleCFont=cmsy8 at 7.9701bp
\newcommand{\styleC}{\styleCFont\color{black}}
\font\styleDFont=cmbx10 at 9.9626bp
\newcommand{\styleD}{\styleDFont\color{black}}
\font\styleEFont=cmr10 at 9.9626bp
\newcommand{\styleE}{\styleEFont\color{black}}
\font\styleFFont=cmsy10 at 9.9626bp
\newcommand{\styleF}{\styleFFont\color{black}}
\font\styleGFont=cmti10 at 9.9626bp
\newcommand{\styleG}{\styleGFont\color{black}}
\font\styleHFont=cmbx12 at 14.3462bp
\newcommand{\styleH}{\styleHFont\color{black}}
\font\styleIFont=cmr10 at 10.9091bp
\newcommand{\styleI}{\styleIFont\color{black}}
\font\styleJFont=cmti10 at 10.9091bp
\newcommand{\styleJ}{\styleJFont\color{black}}
\font\styleKFont=cmsy6 at 5.9776bp
\newcommand{\styleK}{\styleKFont\color{black}}
\font\styleLFont=cmr9 at 8.9664bp
\newcommand{\styleL}{\styleLFont\color{black}}
\font\styleMFont=cmsy10 at 10.9091bp
\newcommand{\styleM}{\styleMFont\color{black}}
\font\styleNFont=cmbx12 at 11.9552bp
\newcommand{\styleN}{\styleNFont\color{black}}
\font\styleOFont=cmbx10 at 10.9091bp
\newcommand{\styleO}{\styleOFont\color{black}}
\font\stylePFont=cmmi10 at 10.9091bp
\newcommand{\styleP}{\stylePFont\color{black}}
\font\styleQFont=cmr8 at 7.9701bp
\newcommand{\styleQ}{\styleQFont\color{black}}
\font\styleRFont=cmmi8 at 7.9701bp
\newcommand{\styleR}{\styleRFont\color{black}}
\begin{document}

\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=black,fill=none,line width=0.398bp] (72,688.383) --(259.197,688.383);
\end{tikzpicture}}
\piece{163.121}{126.695}{\styleA}{Unitile:}
\justified{221.1541}{126.695}{227.7769}{\styleA}{a finite, decisive tile-sliding game}
\justified{221.366}{157.006}{169.2737}{\styleB}{Mark Steere (with AI assistance)}
\piece{390.635}{152.668}{\styleC}{\char3{}}
\justified{271.695}{181.465}{68.6349}{\styleB}{October 2026}
\piece{284.082}{233.694}{\styleD}{Abstract}
\justified{114.217}{251.876}{166.5547}{\styleE}{Unitile is a game for two players on a 5}
\piece{280.765}{251.876}{\styleF}{\char2{}}
\justified{288.514}{251.876}{35.686}{\styleE}{5 board.}
\justified{328.4242}{251.876}{184.348}{\styleE}{Every cell but one holds a red tile or a blue}
\piece{99.273}{263.831}{\styleE}{tile.}
\justified{120.593}{263.831}{161.4141}{\styleE}{The one unoccupied cell is called the}
\piece{285.418}{263.831}{\styleG}{bubble}
\piece{311.642}{263.831}{\styleE}{.}
\justified{319.1239}{263.831}{193.6231}{\styleE}{A move slides a tile into the bubble from an}
\justified{99.273}{275.786}{115.5064}{\styleE}{orthogonally adjacent cell.}
\justified{220.1293}{275.786}{292.6513}{\styleE}{Red tries to unite all the red tiles into one orthogonally connected}
\piece{99.273}{287.741}{\styleE}{group.}
\justified{133.634}{287.741}{161.2845}{\styleE}{Blue tries to unite all the blue tiles.}
\justified{301.5636}{287.741}{128.3282}{\styleE}{When a move unites a color,}
\justified{434.1359}{287.741}{78.6448}{\styleE}{the player of that}
\justified{99.273}{299.696}{47.2925}{\styleE}{color wins.}
\justified{153.1308}{299.696}{103.5413}{\styleE}{Without a further rule,}
\justified{260.8863}{299.696}{175.0927}{\styleE}{the players could slide tiles indefinitely,}
\justified{440.1932}{299.696}{72.6074}{\styleE}{never reaching a}
\justified{99.273}{311.652}{84.2537}{\styleE}{decisive conclusion.}
\justified{187.98}{311.652}{324.8008}{\styleE}{Unitile provides a rule that keeps play marching steadily toward a victory.}
\justified{99.273}{323.607}{216.6566}{\styleE}{A cycle or a deadlocked position can never occur.}
\justified{320.6021}{323.607}{68.0346}{\styleE}{Unitile is finite.}
\justified{393.3191}{323.607}{119.4416}{\styleE}{No rule against repeating a}
\justified{99.273}{335.562}{81.6136}{\styleE}{position is needed.}
\justified{186.7546}{335.562}{212.6417}{\styleE}{Applying the rule requires a computer program.}
\justified{405.2743}{335.562}{107.5064}{\styleE}{The rule uses a function}
\justified{99.273}{347.5169}{127.1527}{\styleE}{that gives each color a value,}
\justified{229.9624}{347.5169}{282.7986}{\styleE}{the average number of random slides needed to unite the tiles of}
\justified{99.273}{359.4719}{198.6044}{\styleE}{that color, starting from the current position.}
\justified{302.3008}{359.4719}{210.4799}{\styleE}{Each value is an exact number, not an estimate.}
\justified{99.273}{371.4269}{225.0751}{\styleE}{Every move must lower the total of the two values,}
\justified{328.0143}{371.4269}{150.1165}{\styleE}{except a move that unites a color.}
\justified{483.4011}{371.4269}{29.3499}{\styleE}{Such a}
\justified{99.273}{383.3829}{176.059}{\styleE}{move ends the game and is always legal.}
\justified{279.9547}{383.3829}{232.7762}{\styleE}{We prove that the player to move always has at least}
\justified{99.273}{395.3379}{67.3273}{\styleE}{one legal move.}
\justified{171.9801}{395.3379}{301.2491}{\styleE}{A computer confirmed the same fact in every position on the board.}
\justified{478.619}{395.3379}{34.1318}{\styleE}{We also}
\justified{99.273}{407.2929}{413.478}{\styleE}{show that a simpler rule of the same kind, but based on the fewest slides needed to unite each}
\justified{99.273}{419.2479}{207.5209}{\styleE}{color, leaves some positions with no legal move.}
\piece{72}{453.6199}{\styleH}{1}
\piece{96.2164}{453.6199}{\styleH}{Introduction}
\justified{72}{477.9719}{334.2766}{\styleI}{Every cell of the Unitile board but one holds a red tile or a blue tile.}
\justified{412.2003}{477.9719}{127.8654}{\styleI}{The one unoccupied cell is}
\justified{72}{491.5219}{45.5128}{\styleI}{called the}
\piece{120.595}{491.5219}{\styleJ}{bubble}
\piece{149.31}{491.5219}{\styleI}{.}
\justified{157.0119}{491.5219}{65.651}{\styleI}{On your turn,}
\justified{225.8592}{491.5219}{314.2475}{\styleI}{you slide a tile of either color into the bubble from an orthogonally}
\justified{72}{505.0709}{62.7164}{\styleI}{adjacent cell.}
\justified{140.4437}{505.0709}{256.6692}{\styleI}{The cell that the tile leaves becomes the new bubble.}
\justified{402.8293}{505.0709}{137.1818}{\styleI}{Red's goal is to unite all the}
\justified{72}{518.6199}{184.7456}{\styleI}{red tiles into a single connected group.}
\justified{261.6002}{518.6199}{231.0001}{\styleI}{Blue's goal is to do the same with the blue tiles.}
\justified{88.937}{532.1689}{300.4366}{\styleI}{As the game has been described so far in this introduction,}
\justified{395.21}{532.1689}{144.8182}{\styleI}{players could shuffle the tiles}
\piece{72}{545.7179}{\styleI}{indefinitely,}
\justified{130.3855}{545.7179}{174.0874}{\styleI}{never reaching a conclusive outcome.}
\justified{309.153}{545.7179}{230.891}{\styleI}{A position could repeat after a number of moves,}
\justified{72}{559.2679}{361.2003}{\styleI}{or you could simply slide the last moved tile back to where it came from.}
\justified{440.5203}{559.2679}{99.48}{\styleI}{The game needs one}
\justified{72}{572.8169}{227.4655}{\styleI}{more rule, a rule that makes the game decisive.}
\justified{304.7456}{572.8169}{235.2656}{\styleI}{The rule must guarantee that the player to move}
\justified{72}{586.3658}{229.942}{\styleI}{always has a legal move and that someone wins.}
\justified{88.937}{599.9149}{263.2693}{\styleI}{You might try a rule that forbids repeating a position,}
\justified{356.2099}{599.9149}{119.8692}{\styleI}{a rule known as superko.}
\justified{481.8173}{599.9149}{58.2763}{\styleI}{Superko has}
\justified{72}{613.4639}{117.3274}{\styleI}{two problems in Unitile:}
\justified{195.3492}{613.4639}{344.7056}{\styleI}{1) a position could arise in which every possible move would repeat an}
\justified{72}{627.0139}{75.6219}{\styleI}{earlier position,}
\justified{152.8147}{627.0139}{232.7238}{\styleI}{leaving the player to move with no legal move,}
\justified{390.7203}{627.0139}{149.3346}{\styleI}{and 2) a move could suddenly}
\justified{72}{640.5629}{419.4986}{\styleI}{be forbidden because it repeats a position that both players have long since forgotten.}
\justified{498.1532}{640.5629}{41.9018}{\styleI}{The first}
\justified{72}{654.1119}{96.0328}{\styleI}{problem is common.}
\justified{172.811}{654.1119}{367.2001}{\styleI}{In 20,000 games in which each player chose at random among the moves that}
\justified{72}{667.6609}{71.7383}{\styleI}{superko allows,}
\justified{146.9456}{667.6609}{393.0983}{\styleI}{30\% of the games deadlocked in a position in which the player to move had no legal}
\piece{72}{681.2098}{\styleI}{move.}
\piece{84.271}{695.035}{\styleK}{\char3{}}
\justified{88.588}{698.844}{53.5294}{\styleL}{The analysis,}
\justified{145.7309}{698.844}{43.5139}{\styleL}{the proofs,}
\justified{192.8583}{698.844}{56.3449}{\styleL}{the programs,}
\justified{252.8166}{698.844}{45.0562}{\styleL}{the figures,}
\justified{301.4862}{698.844}{238.5511}{\styleL}{and the text of this paper were developed in collaboration}
\justified{72}{709.803}{188.7248}{\styleL}{with Claude, an AI model made by Anthropic.}
\piece{303.273}{749.888}{\styleI}{1}
\put(72,-72){\hypertarget{refDoc-Start}{}}
\put(72,-437.625){\hypertarget{refsection.1}{}}
\put(72,0){\pdfbookmark[1]{Introduction}{toc0}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=white] (252.85,616.032) --(252.85,509.7314) --(359.1505,509.7314) --(359.1505,616.032) --(252.85,616.032);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,616.032) --(359.1505,616.032);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,594.7719) --(359.1505,594.7719);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,573.5118) --(359.1505,573.5118);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,552.2517) --(359.1505,552.2517);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,530.9916) --(359.1505,530.9916);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,509.7314) --(359.1505,509.7314);
\path[draw=black,fill=none,line width=0.5978bp] (252.85,616.032) --(252.85,509.7314);
\path[draw=black,fill=none,line width=0.5978bp] (274.1101,616.032) --(274.1101,509.7314);
\path[draw=black,fill=none,line width=0.5978bp] (295.3702,616.032) --(295.3702,509.7314);
\path[draw=black,fill=none,line width=0.5978bp] (316.6303,616.032) --(316.6303,509.7314);
\path[draw=black,fill=none,line width=0.5978bp] (337.8904,616.032) --(337.8904,509.7314);
\path[draw=black,fill=none,line width=0.5978bp] (359.1505,616.032) --(359.1505,509.7314);
\path[draw=black,fill=none,line width=1.3948bp] (252.85,616.032) --(252.85,509.7314) --(359.1505,509.7314) --(359.1505,616.032) --(252.85,616.032);
\path[draw=black,fill=shadeA,line width=1.0959bp] (263.48,520.3615) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (284.7401,520.3615) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (306.0002,520.3615) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (327.2604,520.3615) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (348.5205,520.3615) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (263.48,541.6216) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (284.7401,541.6216) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (306.0002,541.6216) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (327.2604,541.6216) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (348.5205,541.6216) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (263.48,562.8817) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (284.7401,562.8817) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (327.2604,562.8817) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (348.5205,562.8817) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (263.48,584.1418) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (284.7401,584.1418) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (306.0002,584.1418) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (327.2604,584.1418) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (348.5205,584.1418) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (263.48,605.4019) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (284.7401,605.4019) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (306.0002,605.4019) circle[radius=8.0789bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (327.2604,605.4019) circle[radius=8.0789bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (348.5205,605.4019) circle[radius=8.0789bp];
\end{tikzpicture}}
\justified{88.936}{82.959}{451.0802}{\styleI}{What is needed is a rule under which every move brings the game closer to a decisive conclusion}
\justified{72}{96.508}{230.2693}{\styleI}{and the player to move always has a legal move.}
\justified{307.102}{96.508}{189.3055}{\styleI}{Unitile uses a function for this purpose.}
\justified{501.2512}{96.508}{38.7927}{\styleI}{In every}
\piece{72}{110.057}{\styleI}{position,}
\justified{116.2473}{110.057}{423.7969}{\styleI}{the function gives each color a value that measures how far the tiles of that color are from}
\justified{72}{123.606}{62.1273}{\styleI}{being united.}
\justified{138.7746}{123.606}{238.1239}{\styleI}{Every move must lower the total of the two values,}
\justified{380.0403}{123.606}{159.982}{\styleI}{except a move that ends the game}
\justified{72}{137.156}{87.4146}{\styleI}{by uniting a color.}
\justified{164.2037}{137.156}{323.0294}{\styleI}{Whether a move is legal depends only on the position on the board,}
\justified{490.7349}{137.156}{49.3527}{\styleI}{not on the}
\justified{72}{150.705}{116.1383}{\styleI}{moves that came before.}
\justified{88.936}{164.254}{395.8803}{\styleI}{The challenge was to find a function that never leaves a player without a legal move.}
\justified{489.4418}{164.254}{50.5963}{\styleI}{The player}
\justified{72}{177.803}{468.022}{\styleI}{to move is left without a legal move when no move unites a color and every possible move hurts one}
\justified{72}{191.3521}{237.273}{\styleI}{color at least as much as it helps the other color.}
\justified{315.2075}{191.3521}{224.8146}{\styleI}{Obvious choices of function all fail somewhere.}
\justified{72}{204.902}{270.2184}{\styleI}{Here are two ways in which an obvious function can fail.}
\justified{88.936}{218.451}{451.1131}{\styleI}{1) In some positions, every possible move breaks up a group of one color without bringing the}
\justified{72}{232.0001}{179.5638}{\styleI}{other color any closer to being united.}
\justified{256.2547}{232.0001}{61.2437}{\styleI}{For example,}
\justified{320.7711}{232.0001}{219.2947}{\styleI}{if the function counts the groups of each color,}
\justified{72}{245.5491}{215.3893}{\styleI}{every move raises the total of the two values.}
\justified{88.936}{259.0981}{102.011}{\styleI}{2) In other positions,}
\justified{195.0925}{259.0981}{241.0691}{\styleI}{the two colors need the bubble in different places.}
\justified{442.2379}{259.0981}{97.8}{\styleI}{Every possible move}
\justified{72}{272.6481}{468.0439}{\styleI}{brings the bubble closer to where one color needs it and farther from where the other color needs}
\piece{72}{286.1971}{\styleI}{it.}
\justified{87.3709}{286.1971}{452.662}{\styleI}{If the function counts the slides that each color still needs, every such move helps one color by}
\justified{72}{299.7461}{227.8802}{\styleI}{one slide and hurts the other color by one slide.}
\justified{304.7347}{299.7461}{122.5092}{\styleI}{No move lowers the total.}
\justified{88.936}{313.2951}{85.8001}{\styleI}{One function that}
\piece{178.358}{313.2951}{\styleJ}{does}
\justified{202.971}{313.2951}{163.6365}{\styleI}{work is built from random sliding.}
\justified{371.4839}{313.2951}{168.5673}{\styleI}{For each color, imagine sliding tiles}
\justified{72}{326.8441}{259.9747}{\styleI}{at random until the tiles of that color happen to unite.}
\justified{336.7202}{326.8441}{203.3346}{\styleI}{The average number of slides needed is the}
\justified{72}{340.3941}{61.331}{\styleI}{color's value,}
\justified{136.7455}{340.3941}{82.5164}{\styleI}{an exact number.}
\justified{224.0074}{340.3941}{316.0149}{\styleI}{We prove that at least one move always lowers the total of the two}
\piece{72}{353.9431}{\styleI}{values.}
\justified{108.6328}{353.9431}{431.4112}{\styleI}{Determining a color's value requires an extensive calculation that cannot be worked out by}
\piece{72}{367.4921}{\styleI}{hand.}
\justified{103.5273}{367.4921}{236.5747}{\styleI}{A computer must be used to calculate the values.}
\piece{72}{401.8641}{\styleH}{2}
\justified{96.2164}{401.8641}{66.7098}{\styleH}{The rules}
\justified{72}{426.2161}{111.851}{\styleI}{Unitile is played on a 5}
\piece{183.83}{426.2161}{\styleM}{\char2{}}
\justified{192.315}{426.2161}{76.3746}{\styleI}{5 board of cells.}
\justified{274.0569}{426.2161}{147.6546}{\styleI}{Every cell but one holds a tile.}
\justified{427.0788}{426.2161}{112.9745}{\styleI}{Each tile is red or blue.}
\justified{72}{439.7651}{249.0438}{\styleI}{The board has twelve red tiles and twelve blue tiles.}
\justified{325.8875}{439.7651}{176.1273}{\styleI}{The one unoccupied cell is called the}
\piece{505.637}{439.7651}{\styleJ}{bubble}
\piece{534.3521}{439.7651}{\styleI}{.}
\justified{88.9361}{453.3151}{252.3928}{\styleI}{In the starting position, the bubble is the center cell.}
\justified{346.1398}{453.3151}{193.9091}{\styleI}{The 24 tiles fill the other cells in reading}
\piece{72.0001}{466.8641}{\styleI}{order,}
\justified{104.6837}{466.8641}{168.6983}{\styleI}{from left to right within each row,}
\justified{278.1166}{466.8641}{146.8911}{\styleI}{and row by row from the top.}
\justified{432.4805}{466.8641}{107.5855}{\styleI}{The colors of the tiles}
\justified{72.0001}{480.4131}{111.7528}{\styleI}{alternate in that order.}
\justified{189.9383}{480.4131}{64.0255}{\styleI}{The first tile,}
\justified{258.1529}{480.4131}{104.5965}{\styleI}{in the top left corner,}
\justified{366.9385}{480.4131}{34.4509}{\styleI}{is blue.}
\justified{407.5748}{480.4131}{132.491}{\styleI}{Figure 1 shows the starting}
\piece{72.0001}{493.9622}{\styleI}{position.}
\justified{127.022}{635.06}{45.1804}{\styleD}{Figure 1:}
\justified{177.298}{635.06}{95.0731}{\styleE}{The starting position.}
\justified{276.8044}{635.06}{208.2085}{\styleE}{The bubble is the unoccupied cell in the center.}
\justified{88.936}{664.151}{164.3456}{\styleI}{The players alternate sliding tiles,}
\justified{257.5362}{664.151}{89.1927}{\styleI}{one slide per turn,}
\justified{350.9726}{664.151}{88.5164}{\styleI}{starting with Red.}
\justified{445.8163}{664.151}{94.2327}{\styleI}{The player to move}
\justified{72}{677.7}{468.0767}{\styleI}{chooses a tile of either color that is orthogonally adjacent to the bubble and slides it into the bubble.}
\justified{72}{691.249}{261.3383}{\styleI}{The cell that the tile has left becomes the new bubble.}
\justified{338.1929}{691.249}{111.5128}{\styleI}{Figure 2 shows a move.}
\piece{303.273}{749.888}{\styleI}{2}
\put(72,-502.26){\hypertarget{reffigure.caption.1}{}}
\put(72,-386.053){\hypertarget{refsection.2}{}}
\put(406.524,-483.531){\hyperlink{reffigure.caption.1}{\phantom{\rule{42.317bp}{11.69bp}}}}
\put(337.186,-694.367){\hyperlink{reffigure.caption.2}{\phantom{\rule{41.871bp}{11.69bp}}}}
\put(72,0){\pdfbookmark[1]{The rules}{toc1}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=white] (188.641,150.651) --(188.641,72.6969) --(266.5952,72.6969) --(266.5952,150.651) --(188.641,150.651);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,150.651) --(266.5952,150.651);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,135.0602) --(266.5952,135.0602);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,119.4693) --(266.5952,119.4693);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,103.8785) --(266.5952,103.8785);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,88.2877) --(266.5952,88.2877);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,72.6969) --(266.5952,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (188.641,150.651) --(188.641,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (204.2318,150.651) --(204.2318,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (219.8227,150.651) --(219.8227,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (235.4135,150.651) --(235.4135,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (251.0043,150.651) --(251.0043,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (266.5952,150.651) --(266.5952,72.6969);
\path[draw=black,fill=none,line width=1.3948bp] (188.641,150.651) --(188.641,72.6969) --(266.5952,72.6969) --(266.5952,150.651) --(188.641,150.651);
\path[draw=black,fill=shadeA,line width=1.0959bp] (196.4364,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (212.0272,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (227.6181,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (243.2089,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (258.7997,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (196.4364,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (212.0272,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (227.6181,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (243.2089,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (258.7997,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (196.4364,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (212.0272,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (243.2089,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (258.7997,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (196.4364,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (212.0272,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (227.6181,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (243.2089,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (258.7997,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (196.4364,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (212.0272,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (227.6181,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (243.2089,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (258.7997,142.8556) circle[radius=5.9246bp];
\path[draw=white,fill=none,line width=3.3873bp] (227.6181,99.5131) --(227.6181,105.3129);
\path[draw=white,fill=white,line width=1.3096bp] (227.6181,109.2054) ..controls (227.7763,108.7273) and (228.6729,106.6262)..(229.6486,105.3129) --(225.5875,105.3129) ..controls (226.5632,106.6262) and (227.4599,108.7273)..(227.6181,109.2054);
\path[draw=shadeC,fill=none,line width=1.6937bp] (227.6181,99.5131) --(227.6181,105.9933);
\path[draw=shadeC,fill=shadeC,line width=1.0545bp] (227.6181,109.1404) ..controls (227.7469,108.7539) and (228.4771,107.055)..(229.2717,105.9933) --(225.9645,105.9933) ..controls (226.7591,107.055) and (227.4892,108.7539)..(227.6181,109.1404);
\path[draw=none,fill=white] (345.406,150.651) --(345.406,72.6969) --(423.3602,72.6969) --(423.3602,150.651) --(345.406,150.651);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,150.651) --(423.3602,150.651);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,135.0602) --(423.3602,135.0602);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,119.4693) --(423.3602,119.4693);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,103.8785) --(423.3602,103.8785);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,88.2877) --(423.3602,88.2877);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,72.6969) --(423.3602,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (345.406,150.651) --(345.406,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (360.9968,150.651) --(360.9968,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (376.5877,150.651) --(376.5877,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (392.1785,150.651) --(392.1785,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (407.7693,150.651) --(407.7693,72.6969);
\path[draw=black,fill=none,line width=0.5978bp] (423.3602,150.651) --(423.3602,72.6969);
\path[draw=black,fill=none,line width=1.3948bp] (345.406,150.651) --(345.406,72.6969) --(423.3602,72.6969) --(423.3602,150.651) --(345.406,150.651);
\path[draw=black,fill=shadeA,line width=1.0959bp] (353.2014,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (368.7922,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (384.3831,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (399.9739,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (415.5647,80.4923) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (353.2014,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (368.7922,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (399.9739,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (415.5647,96.0831) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (353.2014,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (368.7922,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (384.3831,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (399.9739,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (415.5647,111.6739) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (353.2014,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (368.7922,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (384.3831,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (399.9739,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (415.5647,127.2648) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (353.2014,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (368.7922,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (384.3831,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (399.9739,142.8556) circle[radius=5.9246bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (415.5647,142.8556) circle[radius=5.9246bp];
\end{tikzpicture}}
\piece{220.648}{168.882}{\styleI}{(a)}
\piece{377.11}{168.882}{\styleI}{(b)}
\justified{72}{189.941}{45.5988}{\styleD}{Figure 2:}
\justified{123.535}{189.941}{36.3336}{\styleE}{A move.}
\justified{165.3979}{189.941}{28.3237}{\styleE}{In (a),}
\justified{197.4973}{189.941}{215.4413}{\styleE}{the red tile above the bubble slides down into it.}
\justified{418.4579}{189.941}{28.8816}{\styleE}{In (b),}
\justified{451.1153}{189.941}{88.946}{\styleE}{the cell that the red}
\justified{72}{201.8961}{114.3706}{\styleE}{tile left is the new bubble.}
\piece{88.936}{230.9871}{\styleI}{A}
\piece{101.037}{230.9871}{\styleJ}{group}
\justified{131.71}{230.9871}{231.5892}{\styleI}{is a maximal set of orthogonally interconnected,}
\justified{367.292}{230.9871}{87.6873}{\styleI}{same-colored tiles.}
\justified{460.6847}{230.9871}{46.4073}{\styleI}{A color is}
\piece{511.006}{230.9871}{\styleJ}{united}
\justified{72}{244.5361}{189.9601}{\styleI}{when all of its tiles form a single group.}
\justified{88.936}{258.0851}{237.0547}{\styleI}{The game ends as soon as a move unites a color.}
\justified{332.2198}{258.0851}{144.2619}{\styleI}{The player of that color wins.}
\justified{482.7216}{258.0851}{57.2727}{\styleI}{A move can}
\justified{72}{271.6341}{127.1346}{\styleI}{unite the opponent's color,}
\justified{202.5382}{271.6341}{203.1165}{\styleI}{and a player who makes such a move loses.}
\justified{410.4111}{271.6341}{129.611}{\styleI}{No move unites both colors}
\justified{72}{285.1841}{271.9311}{\styleI}{at once, because a move changes the cell of only one tile.}
\justified{88.936}{298.7331}{208.5056}{\styleI}{These rules alone do not make the game end.}
\justified{301.9579}{298.7331}{60.6982}{\styleI}{For example,}
\justified{365.4925}{298.7331}{174.5346}{\styleI}{after Red slides a tile into the bubble,}
\justified{72}{312.2821}{162.2511}{\styleI}{Blue may slide the same tile back,}
\justified{237.7092}{312.2821}{219.9929}{\styleI}{and the position is exactly the same as before.}
\justified{462.4803}{312.2821}{77.5418}{\styleI}{One further rule}
\justified{72}{325.8311}{144.382}{\styleI}{decides which moves are legal.}
\justified{221.2365}{325.8311}{274.9638}{\styleI}{Before stating the rule, we describe what it must achieve.}
\piece{72}{360.2031}{\styleH}{3}
\justified{96.2164}{360.2031}{212.0225}{\styleH}{What a progress rule must do}
\justified{72}{384.5551}{335.7712}{\styleI}{We look for a function that gives each color a value in every position.}
\justified{413.4002}{384.5551}{126.6436}{\styleI}{A position here means the}
\justified{72}{398.1051}{260.2911}{\styleI}{arrangement of the tiles and the bubble on the board.}
\justified{337.8765}{398.1051}{202.1783}{\styleI}{The value of a color measures how far the}
\justified{72}{411.6541}{192.6111}{\styleI}{tiles of that color are from being united.}
\justified{269.4547}{411.6541}{181.1129}{\styleI}{Two requirements shape the function:}
\justified{88.936}{425.2031}{262.342}{\styleI}{1) Every move must lower the total of the two values,}
\justified{355.5871}{425.2031}{184.4291}{\styleI}{except a move that unites a color and}
\justified{72}{438.7521}{71.9455}{\styleI}{ends the game.}
\justified{149.3564}{438.7521}{140.0947}{\styleI}{As long as the game goes on,}
\justified{293.3238}{438.7521}{246.6764}{\styleI}{the total can never equal or exceed an earlier total.}
\justified{72}{452.3011}{111.9165}{\styleI}{No position can repeat.}
\justified{88.936}{465.8511}{353.3785}{\styleI}{2) The player to move must have at least one legal move in every position.}
\justified{447.0709}{465.8511}{92.9563}{\styleI}{A position in which}
\justified{72}{479.4001}{225.6219}{\styleI}{the player to move has no legal move is called a}
\piece{300.981}{479.4001}{\styleJ}{deadlock}
\piece{340.568}{479.4001}{\styleI}{.}
\justified{348.3571}{479.4001}{191.6729}{\styleI}{We ask for no deadlocks in any position.}
\piece{88.936}{492.9492}{\styleI}{Together,}
\justified{137.4706}{492.9492}{402.5347}{\styleI}{the two requirements bring the game closer to a decisive conclusion with every move.}
\piece{72}{527.3212}{\styleH}{4}
\justified{96.2163}{527.3212}{143.7058}{\styleH}{A function that fails}
\justified{72}{551.6732}{105.2619}{\styleI}{Before giving the rule,}
\justified{180.5455}{551.6732}{333.5351}{\styleI}{we look at a natural attempt at a rule and at what goes wrong with it.}
\piece{518.7824}{551.6732}{\styleI}{This}
\justified{72}{565.2222}{421.4512}{\styleI}{natural attempt uses the fewest slides required to unite a color as the value of the color.}
\justified{88.936}{578.7722}{116.5746}{\styleI}{In the starting position,}
\justified{210.1688}{578.7722}{127.4182}{\styleI}{each color needs 16 slides.}
\justified{344.8852}{578.7722}{195.142}{\styleI}{Consider the rule that every move must}
\justified{72}{592.3212}{346.5276}{\styleI}{lower the total of the fewest slides for red and the fewest slides for blue,}
\justified{422.4003}{592.3212}{117.6109}{\styleI}{unless the move unites a}
\piece{72}{605.8702}{\styleI}{color.}
\justified{104.0945}{605.8702}{76.3528}{\styleI}{Under this rule,}
\justified{184.56}{605.8702}{321.753}{\styleI}{only four different games can be played from the starting position.}
\piece{512.3131}{605.8702}{\styleI}{Every}
\justified{72}{619.4192}{198.3711}{\styleI}{one of the four games reaches a deadlock.}
\justified{88.936}{632.9681}{403.3858}{\styleI}{Figure 3(a) shows the position in which one of the four games reaches a deadlock,}
\justified{497.0235}{632.9681}{43.0146}{\styleI}{after five}
\piece{72}{646.5182}{\styleI}{moves.}
\justified{110.4873}{646.5182}{77.0728}{\styleI}{In this position,}
\justified{191.9237}{646.5182}{185.0074}{\styleI}{red needs 12 slides and blue needs 11.}
\justified{383.542}{646.5182}{156.5018}{\styleI}{The bubble has three neighbors.}
\justified{72}{660.0671}{363.1423}{\styleI}{Sliding the blue tile above the bubble down gives the position of Figure 3(b),}
\justified{438.4258}{660.0671}{101.6617}{\styleI}{in which red needs 13}
\justified{72}{673.6161}{116.7383}{\styleI}{slides and blue needs 12.}
\justified{193.5055}{673.6161}{69.9819}{\styleI}{In Figure 3(a),}
\justified{266.9237}{673.6161}{273.1529}{\styleI}{sliding the red tile below the bubble up gives the position}
\justified{72}{687.1652}{69.0983}{\styleI}{of Figure 3(c),}
\justified{145.0037}{687.1652}{226.7346}{\styleI}{in which red needs 11 slides and blue needs 12.}
\justified{377.2256}{687.1652}{70.9201}{\styleI}{In Figure 3(a),}
\justified{452.0511}{687.1652}{88.0145}{\styleI}{sliding the red tile}
\justified{72}{700.7141}{468.0766}{\styleI}{to the right of the bubble to the left gives the position of Figure 3(d), in which red needs 13 slides}
\justified{72}{714.2642}{88.5601}{\styleI}{and blue needs 10.}
\justified{165.4037}{714.2642}{230.8257}{\styleI}{No move unites a color or lowers the total of 23.}
\justified{401.0839}{714.2642}{128.6182}{\styleI}{The position is a deadlock.}
\piece{303.2729}{749.8881}{\styleI}{3}
\put(72,-65.225){\hypertarget{reffigure.caption.2}{}}
\put(72,-344.392){\hypertarget{refsection.3}{}}
\put(72,-511.51){\hypertarget{refsection.4}{}}
\put(87.94,-636.692){\hyperlink{reffigure.caption.3}{\phantom{\rule{56.662bp}{12.902bp}}}}
\put(377.046,-663.79){\hyperlink{reffigure.caption.3}{\phantom{\rule{55.976bp}{12.9009bp}}}}
\put(205.878,-677.34){\hyperlink{reffigure.caption.3}{\phantom{\rule{55.555bp}{12.902bp}}}}
\put(83.639,-690.889){\hyperlink{reffigure.caption.3}{\phantom{\rule{55.416bp}{12.902bp}}}}
\put(390.045,-690.889){\hyperlink{reffigure.caption.3}{\phantom{\rule{56.022bp}{12.902bp}}}}
\put(345.943,-704.438){\hyperlink{reffigure.caption.3}{\phantom{\rule{56.318bp}{12.902bp}}}}
\put(72,0){\pdfbookmark[1]{What a progress rule must do}{toc2}}
\put(72,0){\pdfbookmark[1]{A function that fails}{toc3}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=white] (121.768,140.728) --(121.768,72.6963) --(189.7997,72.6963) --(189.7997,140.728) --(121.768,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,140.728) --(189.7997,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,127.1217) --(189.7997,127.1217);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,113.5154) --(189.7997,113.5154);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,99.909) --(189.7997,99.909);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,86.3027) --(189.7997,86.3027);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,72.6963) --(189.7997,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,140.728) --(121.768,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (135.3743,140.728) --(135.3743,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (148.9807,140.728) --(148.9807,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (162.587,140.728) --(162.587,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (176.1934,140.728) --(176.1934,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (189.7997,140.728) --(189.7997,72.6963);
\path[draw=black,fill=none,line width=1.3948bp] (121.768,140.728) --(121.768,72.6963) --(189.7997,72.6963) --(189.7997,140.728) --(121.768,140.728);
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (155.7838,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (169.3902,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (182.9965,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (142.1775,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (155.7838,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (169.3902,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (182.9965,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (128.5712,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (142.1775,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,133.9249) circle[radius=5.1705bp];
\path[draw=white,fill=none,line width=3.3873bp] (128.5712,109.7056) --(128.5712,114.6293);
\path[draw=white,fill=white,line width=1.1735bp] (128.5712,118.1168) ..controls (128.7129,117.6885) and (129.5161,115.8059)..(130.3902,114.6293) --(126.7521,114.6293) ..controls (127.6262,115.8059) and (128.4294,117.6885)..(128.5712,118.1168);
\path[draw=shadeC,fill=none,line width=1.6937bp] (128.5712,109.7056) --(128.5712,115.3692);
\path[draw=shadeC,fill=shadeC,line width=0.9184bp] (128.5712,118.1114) ..controls (128.6835,117.7746) and (129.3202,116.2944)..(130.013,115.3692) --(127.1292,115.3692) ..controls (127.8221,116.2944) and (128.4588,117.7746)..(128.5712,118.1114);
\path[draw=white,fill=none,line width=3.3873bp] (128.5712,130.9315) --(128.5712,126.0078);
\path[draw=white,fill=white,line width=1.1735bp] (128.5712,122.5202) ..controls (128.4294,122.9485) and (127.6262,124.8311)..(126.7521,126.0078) --(130.3902,126.0078) ..controls (129.5161,124.8311) and (128.7129,122.9485)..(128.5712,122.5202);
\path[draw=shadeC,fill=none,line width=1.6937bp] (128.5712,130.9315) --(128.5712,125.2678);
\path[draw=shadeC,fill=shadeC,line width=0.9184bp] (128.5712,122.5257) ..controls (128.4588,122.8624) and (127.8221,124.3427)..(127.1292,125.2678) --(130.013,125.2678) ..controls (129.3202,124.3427) and (128.6835,122.8624)..(128.5712,122.5257);
\path[draw=white,fill=none,line width=3.3873bp] (139.1841,120.3185) --(134.2604,120.3185);
\path[draw=white,fill=white,line width=1.1735bp] (130.7728,120.3185) ..controls (131.2011,120.4603) and (133.0837,121.2635)..(134.2604,122.1376) --(134.2604,118.4994) ..controls (133.0837,119.3736) and (131.2011,120.1768)..(130.7728,120.3185);
\path[draw=shadeC,fill=none,line width=1.6937bp] (139.1841,120.3185) --(133.5205,120.3185);
\path[draw=shadeC,fill=shadeC,line width=0.9184bp] (130.7783,120.3185) ..controls (131.1151,120.4309) and (132.5953,121.0676)..(133.5205,121.7604) --(133.5205,118.8766) ..controls (132.5953,119.5695) and (131.1151,120.2062)..(130.7783,120.3185);
\path[draw=none,fill=white] (221.913,140.728) --(221.913,72.6963) --(289.9447,72.6963) --(289.9447,140.728) --(221.913,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,140.728) --(289.9447,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,127.1217) --(289.9447,127.1217);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,113.5154) --(289.9447,113.5154);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,99.909) --(289.9447,99.909);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,86.3027) --(289.9447,86.3027);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,72.6963) --(289.9447,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,140.728) --(221.913,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (235.5193,140.728) --(235.5193,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (249.1257,140.728) --(249.1257,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (262.732,140.728) --(262.732,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (276.3384,140.728) --(276.3384,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (289.9447,140.728) --(289.9447,72.6963);
\path[draw=black,fill=none,line width=1.3948bp] (221.913,140.728) --(221.913,72.6963) --(289.9447,72.6963) --(289.9447,140.728) --(221.913,140.728);
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (269.5352,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (283.1415,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (242.3225,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (269.5352,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (283.1415,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (228.7161,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (242.3225,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,133.9249) circle[radius=5.1705bp];
\path[draw=none,fill=white] (322.057,140.728) --(322.057,72.6963) --(390.0887,72.6963) --(390.0887,140.728) --(322.057,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,140.728) --(390.0887,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,127.1217) --(390.0887,127.1217);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,113.5154) --(390.0887,113.5154);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,99.909) --(390.0887,99.909);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,86.3027) --(390.0887,86.3027);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,72.6963) --(390.0887,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,140.728) --(322.057,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (335.6633,140.728) --(335.6633,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (349.2697,140.728) --(349.2697,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (362.876,140.728) --(362.876,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (376.4824,140.728) --(376.4824,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (390.0887,140.728) --(390.0887,72.6963);
\path[draw=black,fill=none,line width=1.3948bp] (322.057,140.728) --(322.057,72.6963) --(390.0887,72.6963) --(390.0887,140.728) --(322.057,140.728);
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (369.6792,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (383.2856,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (342.4665,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (328.8602,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (369.6792,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (383.2856,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (342.4665,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,133.9249) circle[radius=5.1705bp];
\path[draw=none,fill=white] (422.201,140.728) --(422.201,72.6963) --(490.2327,72.6963) --(490.2327,140.728) --(422.201,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,140.728) --(490.2327,140.728);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,127.1217) --(490.2327,127.1217);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,113.5154) --(490.2327,113.5154);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,99.909) --(490.2327,99.909);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,86.3027) --(490.2327,86.3027);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,72.6963) --(490.2327,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,140.728) --(422.201,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (435.8073,140.728) --(435.8073,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (449.4137,140.728) --(449.4137,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (463.02,140.728) --(463.02,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (476.6263,140.728) --(476.6263,72.6963);
\path[draw=black,fill=none,line width=0.5978bp] (490.2327,140.728) --(490.2327,72.6963);
\path[draw=black,fill=none,line width=1.3948bp] (422.201,140.728) --(422.201,72.6963) --(490.2327,72.6963) --(490.2327,140.728) --(422.201,140.728);
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (456.2168,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (469.8232,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (483.4295,79.4995) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,93.1058) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (442.6105,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,106.7122) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (429.0042,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (456.2168,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (469.8232,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (483.4295,120.3185) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (429.0042,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (442.6105,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,133.9249) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,133.9249) circle[radius=5.1705bp];
\end{tikzpicture}}
\justified{130.656}{157.964}{50.2477}{\styleL}{red needs 12}
\justified{128.619}{171.513}{54.3274}{\styleL}{blue needs 11}
\piece{148.814}{186.058}{\styleI}{(a)}
\justified{230.8}{157.964}{50.2477}{\styleL}{red needs 13}
\justified{228.763}{171.513}{54.3274}{\styleL}{blue needs 12}
\piece{248.655}{186.058}{\styleI}{(b)}
\justified{330.945}{157.964}{50.2477}{\styleL}{red needs 11}
\justified{328.907}{171.513}{54.3274}{\styleL}{blue needs 12}
\piece{349.405}{186.058}{\styleI}{(c)}
\justified{431.089}{157.964}{50.2477}{\styleL}{red needs 13}
\justified{429.051}{171.513}{54.3274}{\styleL}{blue needs 10}
\piece{448.943}{186.058}{\styleI}{(d)}
\justified{72}{207.117}{45.4892}{\styleD}{Figure 3:}
\justified{123.202}{207.117}{344.4769}{\styleE}{A game under the rule built on the fewest slides can reach the position in (a),}
\justified{471.3352}{207.117}{68.6922}{\styleE}{five moves from}
\justified{72}{219.072}{91.8352}{\styleE}{the starting position.}
\justified{168.3682}{219.072}{247.4909}{\styleE}{The three possible moves in (a) lead to (b), (c), and (d).}
\justified{420.3921}{219.072}{119.6608}{\styleE}{Each of the five moves that}
\justified{72}{231.027}{204.7614}{\styleE}{lead to (a) lowers the total of the fewest slides.}
\justified{281.1848}{231.027}{151.4912}{\styleE}{No move from (a) lowers the total.}
\piece{72}{268.986}{\styleH}{5}
\justified{96.2164}{268.986}{144.4375}{\styleH}{Random-slide values}
\piece{72}{293.736}{\styleN}{5.1}
\justified{102.6531}{293.736}{82.9093}{\styleN}{The definition}
\justified{72}{314.331}{151.7783}{\styleI}{Imagine sliding tiles at random.}
\justified{228.611}{314.331}{311.4438}{\styleI}{At each step, one of the tiles orthogonally adjacent to the bubble}
\justified{72}{327.88}{96.6546}{\styleI}{is chosen at random,}
\justified{171.7528}{327.88}{127.7019}{\styleI}{each with the same chance.}
\justified{304.0801}{327.88}{177.4255}{\styleI}{The chosen tile slides into the bubble.}
\justified{486.1311}{327.88}{53.8908}{\styleI}{The bubble}
\justified{72}{341.429}{282.5674}{\styleI}{has two, three, or four neighbors, depending on where it is.}
\justified{359.411}{341.429}{180.6544}{\styleI}{Whether the chosen tile is red or blue}
\justified{72}{354.979}{160.6802}{\styleI}{makes no difference to the choice.}
\justified{72}{377.494}{69.6001}{\styleO}{Definition 1.}
\piece{147.202}{377.494}{\styleI}{Let}
\piece{167.855}{377.494}{\styleP}{P}
\justified{181.117}{377.494}{67.1346}{\styleI}{be a position.}
\justified{256.4225}{377.494}{55.56}{\styleI}{Red's value}
\piece{316.717}{377.494}{\styleP}{r}
\piece{321.942}{377.494}{\styleI}{(}
\piece{326.184}{377.494}{\styleP}{P}
\justified{334.703}{377.494}{205.3091}{\styleI}{) is the average number of random slides,}
\justified{72}{391.043}{62.8582}{\styleI}{starting from}
\piece{138.475}{391.043}{\styleP}{P}
\justified{146.994}{391.043}{144.6656}{\styleI}{, until the red tiles are united.}
\justified{296.5032}{391.043}{57.1854}{\styleI}{Blue's value}
\piece{357.285}{391.043}{\styleP}{b}
\piece{361.967}{391.043}{\styleI}{(}
\piece{366.209}{391.043}{\styleP}{P}
\justified{374.728}{391.043}{165.2946}{\styleI}{) is the average number of random}
\piece{72}{404.593}{\styleI}{slides,}
\justified{103.691}{404.593}{62.1818}{\styleI}{starting from}
\piece{168.817}{404.593}{\styleP}{P}
\piece{177.336}{404.593}{\styleI}{,}
\justified{183.456}{404.593}{139.44}{\styleI}{until the blue tiles are united.}
\justified{327.5215}{404.593}{149.6837}{\styleI}{When the red tiles are united in}
\piece{480.102}{404.593}{\styleP}{P}
\piece{488.62}{404.593}{\styleI}{,}
\piece{494.741}{404.593}{\styleP}{r}
\piece{499.966}{404.593}{\styleI}{(}
\piece{504.208}{404.593}{\styleP}{P}
\justified{512.7271}{404.593}{27.2836}{\styleI}{) = 0.}
\justified{72.0001}{418.142}{158.6074}{\styleI}{When the blue tiles are united in}
\piece{234.2121}{418.142}{\styleP}{P}
\piece{242.7311}{418.142}{\styleI}{,}
\piece{249.3981}{418.142}{\styleP}{b}
\piece{254.0801}{418.142}{\styleI}{(}
\piece{258.3221}{418.142}{\styleP}{P}
\justified{266.8411}{418.142}{27.2836}{\styleI}{) = 0.}
\justified{88.9361}{440.657}{132.0547}{\styleI}{The random sliding behind}
\piece{225.4351}{440.657}{\styleP}{r}
\piece{230.6591}{440.657}{\styleI}{(}
\piece{234.9021}{440.657}{\styleP}{P}
\justified{243.4211}{440.657}{191.8037}{\styleI}{) goes on until the red tiles are united,}
\justified{439.9266}{440.657}{100.1018}{\styleI}{even if the blue tiles}
\justified{72.0001}{454.207}{94.9419}{\styleI}{become united first.}
\justified{88.9371}{467.756}{262.6911}{\styleI}{The random sliding unites the red tiles sooner or later.}
\justified{356.5154}{467.756}{183.5128}{\styleI}{From every position, some sequence of}
\justified{72.0001}{481.3051}{119.4001}{\styleI}{slides unites the red tiles.}
\justified{196.0802}{481.3051}{234.9601}{\styleI}{From wherever the random sliding happens to be,}
\justified{434.2585}{481.3051}{105.7963}{\styleI}{random sliding follows}
\justified{72.0001}{494.8541}{285.1203}{\styleI}{such a sequence with a chance that is small but never zero.}
\justified{362.5312}{494.8541}{177.4801}{\styleI}{The chance that random sliding goes}
\justified{72.0001}{508.4031}{227.9783}{\styleI}{on forever without uniting the red tiles is zero,}
\piece{304.2875}{508.4031}{\styleI}{and}
\piece{326.0151}{508.4031}{\styleP}{r}
\piece{331.2391}{508.4031}{\styleI}{(}
\piece{335.4821}{508.4031}{\styleP}{P}
\justified{344.0011}{508.4031}{96.5237}{\styleI}{) is a finite average.}
\justified{447.0048}{508.4031}{93}{\styleI}{The same holds for}
\piece{72.0001}{521.9531}{\styleP}{b}
\piece{76.6821}{521.9531}{\styleI}{(}
\piece{80.9241}{521.9531}{\styleP}{P}
\piece{89.4431}{521.9531}{\styleI}{).}
\justified{88.9371}{535.5021}{286.1675}{\styleI}{An average of a random quantity can be an exact number.}
\justified{381.7591}{535.5021}{82.7564}{\styleI}{The roll of a die,}
\justified{468.9119}{535.5021}{59.4327}{\styleI}{for example,}
\piece{532.73}{535.5021}{\styleI}{is}
\piece{72.0001}{549.0511}{\styleI}{random,}
\justified{115.702}{549.0511}{165.8729}{\styleI}{but the average roll is exactly 3.5.}
\justified{287.9239}{549.0511}{81.8728}{\styleI}{In the same way,}
\piece{374.0331}{549.0511}{\styleP}{r}
\piece{379.2581}{549.0511}{\styleI}{(}
\piece{383.5011}{549.0511}{\styleP}{P}
\justified{392.0201}{549.0511}{147.9818}{\styleI}{) is one exact number for each}
\piece{72.0001}{562.6001}{\styleI}{position}
\piece{113.5761}{562.6001}{\styleP}{P}
\piece{122.0951}{562.6001}{\styleI}{.}
\piece{72.0001}{591.813}{\styleN}{5.2}
\justified{102.6533}{591.813}{95.1753}{\styleN}{The Unitile rule}
\justified{72.0001}{612.4081}{68.0401}{\styleO}{Definition 2.}
\justified{144.8341}{612.4081}{395.1713}{\styleI}{The player to move must make a move that either unites a color or lowers the total}
\piece{72.0001}{625.957}{\styleP}{r}
\piece{77.2251}{625.957}{\styleI}{(}
\piece{81.4671}{625.957}{\styleP}{P}
\justified{89.9861}{625.957}{15.1527}{\styleI}{) +}
\piece{107.5621}{625.957}{\styleP}{b}
\piece{112.2441}{625.957}{\styleI}{(}
\piece{116.4861}{625.957}{\styleP}{P}
\piece{125.0051}{625.957}{\styleI}{).}
\justified{88.9361}{648.472}{206.3346}{\styleI}{A move that unites a color ends the game.}
\justified{301.3035}{648.472}{175.2983}{\styleI}{The rule always allows such a move,}
\justified{480.7254}{648.472}{59.2582}{\styleI}{even a move}
\justified{72.0001}{662.0221}{295.0038}{\styleI}{that unites the opponent's color or does not lower the total.}
\justified{374.3567}{662.0221}{165.6764}{\styleI}{Every other legal move lowers the}
\piece{72.0001}{675.571}{\styleI}{total.}
\justified{88.9361}{689.1201}{304.7348}{\styleI}{The Unitile rule meets the first requirement of a progress rule.}
\justified{400.3364}{689.1201}{139.68}{\styleI}{Every legal move either ends}
\justified{72.0001}{702.6691}{137.0838}{\styleI}{the game or lowers the total.}
\justified{213.8948}{702.6691}{246.3819}{\styleI}{The Unitile rule also meets the second requirement.}
\justified{465.0876}{702.6691}{74.9127}{\styleI}{No position is a}
\piece{72.0001}{716.218}{\styleI}{deadlock.}
\justified{121.3965}{716.218}{107.0619}{\styleI}{The proof comes next.}
\piece{303.2731}{749.8881}{\styleI}{4}
\put(72,-65.225){\hypertarget{reffigure.caption.3}{}}
\put(72,-251.053){\hypertarget{refsection.5}{}}
\put(72,-279.789){\hypertarget{refsubsection.5.1}{}}
\put(72,-579.987){\hypertarget{refsubsection.5.2}{}}
\put(72,-363.945){\hypertarget{reftheorem.1}{}}
\put(72,-598.858){\hypertarget{reftheorem.2}{}}
\put(72,0){\pdfbookmark[1]{Random-slide values}{toc4}}
\put(72,0){\pdfbookmark[2]{The definition}{toc5}}
\put(72,0){\pdfbookmark[2]{The Unitile rule}{toc6}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=black,fill=none,line width=0.436bp] (289.96,144.014) --(380.633,144.014);
\path[draw=black,fill=none,line width=0.436bp] (218.752,250.886) --(430.022,250.886);
\path[draw=black,fill=none,line width=0.436bp] (218.752,289.658) --(367.56,289.658);
\path[draw=black,fill=none,line width=0.436bp] (218.752,328.431) --(224.775,328.431);
\path[draw=black,fill=none,line width=0.436bp] (240.499,328.431) --(369.951,328.431);
\path[draw=black,fill=none,line width=0.436bp] (237.54,367.203) --(366.992,367.203);
\path[draw=black,fill=none,line width=0.398bp] (532.286,369.931) --(532.286,362.567);
\path[draw=black,fill=none,line width=0.398bp] (532.485,362.766) --(539.031,362.766);
\path[draw=black,fill=none,line width=0.398bp] (532.485,369.731) --(539.031,369.731);
\path[draw=black,fill=none,line width=0.398bp] (539.23,369.931) --(539.23,362.567);
\end{tikzpicture}}
\piece{72}{82.959}{\styleN}{5.3}
\justified{102.6531}{82.959}{138.0945}{\styleN}{The averaging equation}
\justified{72}{103.554}{53.651}{\styleO}{Lemma 3.}
\piece{130.224}{103.554}{\styleJ}{Let}
\piece{148.587}{103.554}{\styleP}{P}
\justified{160.543}{103.554}{232.5821}{\styleJ}{be a position in which the red tiles are not united.}
\piece{397.9906}{103.554}{\styleJ}{Let}
\piece{416.352}{103.554}{\styleP}{P}
\piece{423.356}{105.1899}{\styleQ}{1}
\justified{428.088}{103.554}{31.2545}{\styleP}{\char59{} \char58{} \char58{} \char58{} \char59{} P}
\piece{459.334}{105.3309}{\styleR}{k}
\justified{467.891}{103.554}{72.1092}{\styleJ}{be the positions}
\justified{72}{117.103}{36.5127}{\styleJ}{that the}
\piece{112.424}{117.103}{\styleP}{k}
\justified{122.35}{117.103}{134.8037}{\styleJ}{possible slides lead to, where}
\piece{261.046}{117.103}{\styleP}{k}
\justified{270.971}{117.103}{60.371}{\styleJ}{is 2, 3, or 4.}
\piece{336.3601}{117.103}{\styleJ}{Then}
\piece{227.142}{146.741}{\styleP}{r}
\piece{232.367}{146.741}{\styleI}{(}
\piece{236.609}{146.741}{\styleP}{P}
\justified{245.128}{146.741}{30.3055}{\styleI}{) = 1}
\piece{277.8553}{146.741}{\styleI}{+}
\piece{289.96}{139.361}{\styleP}{r}
\piece{295.184}{139.361}{\styleI}{(}
\piece{299.427}{139.361}{\styleP}{P}
\piece{306.431}{140.9969}{\styleQ}{1}
\justified{311.163}{139.361}{15.1527}{\styleI}{) +}
\justified{328.739}{139.361}{12.7309}{\styleM}{\char1{} \char1{} \char1{}}
\piece{343.89}{139.361}{\styleI}{+}
\piece{354.799}{139.361}{\styleP}{r}
\piece{360.024}{139.361}{\styleI}{(}
\piece{364.266}{139.361}{\styleP}{P}
\piece{371.27}{141.1379}{\styleR}{k}
\piece{376.39}{139.361}{\styleI}{)}
\piece{332.285}{154.224}{\styleP}{k}
\piece{381.828}{146.741}{\styleP}{\char58{}}
\justified{72}{173.755}{464.8042}{\styleJ}{The same equation holds for Blue's value, in every position in which the blue tiles are not united.}
\piece{72}{196.271}{\styleJ}{Proof.}
\justified{106.182}{196.271}{112.1346}{\styleI}{One random slide from}
\piece{222.609}{196.271}{\styleP}{P}
\justified{235.431}{196.271}{37.7019}{\styleI}{leads to}
\piece{277.433}{196.271}{\styleP}{P}
\piece{284.436}{197.907}{\styleQ}{1}
\piece{289.169}{196.271}{\styleI}{,}
\piece{296.67}{196.271}{\styleP}{P}
\piece{303.673}{197.907}{\styleQ}{2}
\piece{308.406}{196.271}{\styleI}{,}
\justified{315.9114}{196.271}{17.5854}{\styleI}{. . . ,}
\piece{337.9586}{196.271}{\styleI}{or}
\piece{351.984}{196.271}{\styleP}{P}
\piece{358.988}{198.048}{\styleR}{k}
\piece{364.107}{196.271}{\styleI}{,}
\justified{371.6124}{196.271}{139.7455}{\styleI}{each with the same chance 1}
\piece{511.369}{196.271}{\styleP}{\char61{}k}
\justified{522.847}{196.271}{17.16}{\styleI}{. If}
\justified{72}{209.82}{103.0583}{\styleI}{the first slide leads to}
\piece{178.646}{209.82}{\styleP}{P}
\piece{185.65}{211.456}{\styleR}{i}
\justified{189.031}{209.82}{167.5637}{\styleI}{, random sliding needs, on average,}
\piece{360.174}{209.82}{\styleP}{r}
\piece{365.399}{209.82}{\styleI}{(}
\piece{369.641}{209.82}{\styleP}{P}
\piece{376.645}{211.456}{\styleR}{i}
\justified{380.026}{209.82}{122.7601}{\styleI}{) further slides, totaling 1}
\piece{505.1206}{209.82}{\styleI}{+}
\piece{515.905}{209.82}{\styleP}{r}
\piece{521.13}{209.82}{\styleI}{(}
\piece{525.373}{209.82}{\styleP}{P}
\piece{532.376}{211.456}{\styleR}{i}
\piece{535.758}{209.82}{\styleI}{)}
\piece{72}{223.369}{\styleI}{slides.}
\justified{105.4473}{223.369}{54.4582}{\styleI}{Red's value}
\piece{163.546}{223.369}{\styleP}{r}
\piece{168.77}{223.369}{\styleI}{(}
\piece{173.013}{223.369}{\styleP}{P}
\justified{181.532}{223.369}{113.4765}{\styleI}{) is the average of these}
\piece{298.653}{223.369}{\styleP}{k}
\piece{308.312}{223.369}{\styleI}{averages.}
\piece{180.783}{253.613}{\styleP}{r}
\piece{186.007}{253.613}{\styleI}{(}
\piece{190.25}{253.613}{\styleP}{P}
\justified{198.769}{253.613}{15.7636}{\styleI}{) =}
\justified{218.752}{246.233}{20.6073}{\styleI}{(1 +}
\piece{241.782}{246.233}{\styleP}{r}
\piece{247.007}{246.233}{\styleI}{(}
\piece{251.25}{246.233}{\styleP}{P}
\piece{258.253}{247.8701}{\styleQ}{1}
\justified{262.986}{246.233}{42.4364}{\styleI}{)) + (1 +}
\piece{307.834}{246.233}{\styleP}{r}
\piece{313.059}{246.233}{\styleI}{(}
\piece{317.301}{246.233}{\styleP}{P}
\piece{324.305}{247.8701}{\styleQ}{2}
\justified{329.037}{246.233}{19.3964}{\styleI}{)) +}
\justified{350.856}{246.233}{12.7309}{\styleM}{\char1{} \char1{} \char1{}}
\justified{366.007}{246.233}{31.5164}{\styleI}{+ (1 +}
\piece{399.946}{246.233}{\styleP}{r}
\piece{405.171}{246.233}{\styleI}{(}
\piece{409.413}{246.233}{\styleP}{P}
\piece{416.417}{248.01}{\styleR}{k}
\piece{421.537}{246.233}{\styleI}{))}
\piece{321.376}{261.096}{\styleP}{k}
\piece{206.041}{292.386}{\styleI}{=}
\piece{218.752}{285.006}{\styleP}{k}
\piece{227.199}{285.006}{\styleI}{+}
\piece{238.108}{285.006}{\styleP}{r}
\piece{243.333}{285.006}{\styleI}{(}
\piece{247.575}{285.006}{\styleP}{P}
\piece{254.579}{286.642}{\styleQ}{1}
\justified{259.311}{285.006}{15.1527}{\styleI}{) +}
\piece{276.887}{285.006}{\styleP}{r}
\piece{282.112}{285.006}{\styleI}{(}
\piece{286.354}{285.006}{\styleP}{P}
\piece{293.358}{286.642}{\styleQ}{2}
\justified{298.09}{285.006}{15.1527}{\styleI}{) +}
\justified{315.666}{285.006}{12.7309}{\styleM}{\char1{} \char1{} \char1{}}
\piece{330.817}{285.006}{\styleI}{+}
\piece{341.727}{285.006}{\styleP}{r}
\piece{346.951}{285.006}{\styleI}{(}
\piece{351.194}{285.006}{\styleP}{P}
\piece{358.197}{286.783}{\styleR}{k}
\piece{363.317}{285.006}{\styleI}{)}
\piece{290.145}{299.869}{\styleP}{k}
\piece{206.041}{331.158}{\styleI}{=}
\piece{218.752}{323.778}{\styleP}{k}
\piece{218.752}{338.641}{\styleP}{k}
\piece{228.395}{331.158}{\styleI}{+}
\piece{240.499}{323.778}{\styleP}{r}
\piece{245.724}{323.778}{\styleI}{(}
\piece{249.966}{323.778}{\styleP}{P}
\piece{256.97}{325.414}{\styleQ}{1}
\justified{261.702}{323.778}{15.1527}{\styleI}{) +}
\piece{279.278}{323.778}{\styleP}{r}
\piece{284.503}{323.778}{\styleI}{(}
\piece{288.745}{323.778}{\styleP}{P}
\piece{295.749}{325.414}{\styleQ}{2}
\justified{300.481}{323.778}{15.1527}{\styleI}{) +}
\justified{318.057}{323.778}{12.7309}{\styleM}{\char1{} \char1{} \char1{}}
\piece{333.208}{323.778}{\styleI}{+}
\piece{344.118}{323.778}{\styleP}{r}
\piece{349.342}{323.778}{\styleI}{(}
\piece{353.585}{323.778}{\styleP}{P}
\piece{360.589}{325.555}{\styleR}{k}
\piece{365.708}{323.778}{\styleI}{)}
\piece{302.214}{338.641}{\styleP}{k}
\piece{206.041}{369.931}{\styleI}{=}
\justified{217.561}{369.931}{16.3636}{\styleI}{1 +}
\piece{237.54}{362.55}{\styleP}{r}
\piece{242.765}{362.55}{\styleI}{(}
\piece{247.007}{362.55}{\styleP}{P}
\piece{254.011}{364.187}{\styleQ}{1}
\justified{258.743}{362.55}{15.1527}{\styleI}{) +}
\piece{276.319}{362.55}{\styleP}{r}
\piece{281.544}{362.55}{\styleI}{(}
\piece{285.786}{362.55}{\styleP}{P}
\piece{292.79}{364.187}{\styleQ}{2}
\justified{297.522}{362.55}{15.1527}{\styleI}{) +}
\justified{315.098}{362.55}{12.7309}{\styleM}{\char1{} \char1{} \char1{}}
\piece{330.249}{362.55}{\styleI}{+}
\piece{341.158}{362.55}{\styleP}{r}
\piece{346.383}{362.55}{\styleI}{(}
\piece{350.626}{362.55}{\styleP}{P}
\piece{357.629}{364.328}{\styleR}{k}
\piece{362.749}{362.55}{\styleI}{)}
\piece{299.254}{377.414}{\styleP}{k}
\piece{368.187}{369.931}{\styleP}{\char58{}}
\justified{88.936}{397.551}{320.3894}{\styleI}{The averaging equation is a standard result of probability theory [1,}
\justified{412.5326}{397.551}{57.6436}{\styleI}{Section 1.3].}
\justified{474.8344}{397.551}{65.28}{\styleI}{In probability}
\piece{72}{411.1}{\styleI}{theory,}
\justified{109.0909}{411.1}{430.9421}{\styleI}{the average number of random steps needed to reach a goal is called an expected hitting}
\piece{72}{424.649}{\styleI}{time.}
\justified{102.0873}{424.649}{91.4728}{\styleI}{As far as we know,}
\justified{197.6183}{424.649}{342.4256}{\styleI}{expected hitting times have not been used before to build the rule of a}
\piece{72}{438.198}{\styleI}{game.}
\justified{88.936}{451.747}{45.6437}{\styleI}{In words,}
\justified{139.8488}{451.747}{374.444}{\styleI}{the averaging equation says that the average of Red's values one slide after}
\piece{519.204}{451.747}{\styleP}{P}
\piece{532.667}{451.747}{\styleI}{is}
\justified{72}{465.297}{161.0074}{\styleI}{exactly 1 less than Red's value in}
\piece{236.905}{465.297}{\styleP}{P}
\piece{245.424}{465.297}{\styleI}{.}
\justified{254.0967}{465.297}{285.9494}{\styleI}{Figure 4 shows the values in the starting position and after}
\justified{72}{478.846}{177.6001}{\styleI}{each of the four possible first moves.}
\justified{256.2656}{478.846}{209.4549}{\styleI}{Both colors start with the value 1147.1914.}
\justified{472.3859}{478.846}{67.6583}{\styleI}{After the four}
\justified{72}{492.3951}{53.9891}{\styleI}{first moves,}
\justified{129.2946}{492.3951}{129.0982}{\styleI}{Red's values are 1146.4013,}
\piece{261.6983}{492.3951}{\styleI}{1145.6054,}
\piece{314.7166}{492.3951}{\styleI}{1148.5855,}
\justified{367.7239}{492.3951}{70.5274}{\styleI}{and 1144.1736.}
\justified{442.964}{492.3951}{97.0473}{\styleI}{The average of these}
\justified{72}{505.9441}{261.3166}{\styleI}{four values is 1146.1914, exactly 1 less than 1147.1914.}
\justified{338.1494}{505.9441}{201.8727}{\styleI}{Blue's values after the four first moves are}
\justified{72}{519.493}{191.9456}{\styleI}{the same four values in a different order,}
\justified{267.3274}{519.493}{272.7056}{\styleI}{and their average is again exactly 1 less than Blue's value}
\justified{72}{533.0431}{113.2146}{\styleI}{in the starting position.}
\piece{303.273}{749.8881}{\styleI}{5}
\put(72,-72){\hypertarget{refsubsection.5.3}{}}
\put(72,-90.004){\hypertarget{reftheorem.3}{}}
\put(396.747,-401.274){\hyperlink{refcite.norris}{\phantom{\rule{71.311bp}{12.901bp}}}}
\put(253.096,-468.414){\hyperlink{reffigure.caption.5}{\phantom{\rule{42.135bp}{11.689bp}}}}
\put(72,0){\pdfbookmark[2]{The averaging equation}{toc7}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=white] (263.48,157.738) --(263.48,72.6967) --(348.5213,72.6967) --(348.5213,157.738) --(263.48,157.738);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,157.738) --(348.5213,157.738);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,140.7297) --(348.5213,140.7297);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,123.7215) --(348.5213,123.7215);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,106.7132) --(348.5213,106.7132);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,89.705) --(348.5213,89.705);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,72.6967) --(348.5213,72.6967);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,157.738) --(263.48,72.6967);
\path[draw=black,fill=none,line width=0.5978bp] (280.4883,157.738) --(280.4883,72.6967);
\path[draw=black,fill=none,line width=0.5978bp] (297.4965,157.738) --(297.4965,72.6967);
\path[draw=black,fill=none,line width=0.5978bp] (314.5048,157.738) --(314.5048,72.6967);
\path[draw=black,fill=none,line width=0.5978bp] (331.513,157.738) --(331.513,72.6967);
\path[draw=black,fill=none,line width=0.5978bp] (348.5213,157.738) --(348.5213,72.6967);
\path[draw=black,fill=none,line width=1.3948bp] (263.48,157.738) --(263.48,72.6967) --(348.5213,72.6967) --(348.5213,157.738) --(263.48,157.738);
\path[draw=black,fill=shadeA,line width=1.0959bp] (271.9841,81.2008) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (288.9924,81.2008) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (306.0006,81.2008) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (323.0089,81.2008) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (340.0172,81.2008) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (271.9841,98.2091) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (288.9924,98.2091) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (306.0006,98.2091) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (323.0089,98.2091) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (340.0172,98.2091) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (271.9841,115.2173) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (288.9924,115.2173) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (323.0089,115.2173) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (340.0172,115.2173) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (271.9841,132.2256) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (288.9924,132.2256) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (306.0006,132.2256) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (323.0089,132.2256) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (340.0172,132.2256) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (271.9841,149.2339) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (288.9924,149.2339) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (306.0006,149.2339) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (323.0089,149.2339) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (340.0172,149.2339) circle[radius=6.4632bp];
\path[draw=white,fill=none,line width=3.3873bp] (306.0006,101.9509) --(306.0006,107.1811);
\path[draw=white,fill=white,line width=1.2189bp] (306.0006,110.8086) ..controls (306.1484,110.3631) and (306.9858,108.405)..(307.8972,107.1811) --(304.1041,107.1811) ..controls (305.0154,108.405) and (305.8529,110.3631)..(306.0006,110.8086);
\path[draw=shadeC,fill=none,line width=1.6937bp] (306.0006,101.9509) --(306.0006,107.8189);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (306.0006,110.7009) ..controls (306.119,110.347) and (306.79,108.7913)..(307.5202,107.8189) --(304.4811,107.8189) ..controls (305.2113,108.7913) and (305.8822,110.347)..(306.0006,110.7009);
\path[draw=white,fill=none,line width=3.3873bp] (292.7342,115.2173) --(297.9644,115.2173);
\path[draw=white,fill=white,line width=1.2189bp] (301.5919,115.2173) ..controls (301.1464,115.0696) and (299.1882,114.2321)..(297.9644,113.3208) --(297.9644,117.1139) ..controls (299.1882,116.2026) and (301.1464,115.3651)..(301.5919,115.2173);
\path[draw=shadeC,fill=none,line width=1.6937bp] (292.7342,115.2173) --(298.6022,115.2173);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (301.4843,115.2173) ..controls (301.1303,115.0989) and (299.5746,114.428)..(298.6022,113.6978) --(298.6022,116.7369) ..controls (299.5746,116.0067) and (301.1303,115.3358)..(301.4843,115.2173);
\path[draw=white,fill=none,line width=3.3873bp] (319.2671,115.2173) --(314.0369,115.2173);
\path[draw=white,fill=white,line width=1.2189bp] (310.4094,115.2173) ..controls (310.8549,115.3651) and (312.813,116.2026)..(314.0369,117.1139) --(314.0369,113.3208) ..controls (312.813,114.2321) and (310.8549,115.0696)..(310.4094,115.2173);
\path[draw=shadeC,fill=none,line width=1.6937bp] (319.2671,115.2173) --(313.3991,115.2173);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (310.5171,115.2173) ..controls (310.871,115.3358) and (312.4267,116.0067)..(313.3991,116.7369) --(313.3991,113.6978) ..controls (312.4267,114.428) and (310.871,115.0989)..(310.5171,115.2173);
\path[draw=white,fill=none,line width=3.3873bp] (306.0006,128.4838) --(306.0006,123.2536);
\path[draw=white,fill=white,line width=1.2189bp] (306.0006,119.6261) ..controls (305.8529,120.0716) and (305.0154,122.0297)..(304.1041,123.2536) --(307.8972,123.2536) ..controls (306.9858,122.0297) and (306.1484,120.0716)..(306.0006,119.6261);
\path[draw=shadeC,fill=none,line width=1.6937bp] (306.0006,128.4838) --(306.0006,122.6158);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (306.0006,119.7337) ..controls (305.8822,120.0877) and (305.2113,121.6434)..(304.4811,122.6158) --(307.5202,122.6158) ..controls (306.79,121.6434) and (306.119,120.0877)..(306.0006,119.7337);
\path[draw=none,fill=white] (121.768,299.031) --(121.768,230.9993) --(189.7997,230.9993) --(189.7997,299.031) --(121.768,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,299.031) --(189.7997,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,285.4247) --(189.7997,285.4247);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,271.8183) --(189.7997,271.8183);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,258.212) --(189.7997,258.212);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,244.6056) --(189.7997,244.6056);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,230.9993) --(189.7997,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,299.031) --(121.768,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (135.3743,299.031) --(135.3743,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (148.9807,299.031) --(148.9807,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (162.587,299.031) --(162.587,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (176.1934,299.031) --(176.1934,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (189.7997,299.031) --(189.7997,230.9993);
\path[draw=black,fill=none,line width=1.3948bp] (121.768,299.031) --(121.768,230.9993) --(189.7997,230.9993) --(189.7997,299.031) --(121.768,299.031);
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (155.7838,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (169.3902,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (182.9965,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (128.5712,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (142.1775,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (155.7838,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (169.3902,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (182.9965,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (128.5712,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (142.1775,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,292.2278) circle[radius=5.1705bp];
\path[draw=none,fill=white] (221.913,299.031) --(221.913,230.9993) --(289.9447,230.9993) --(289.9447,299.031) --(221.913,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,299.031) --(289.9447,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,285.4247) --(289.9447,285.4247);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,271.8183) --(289.9447,271.8183);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,258.212) --(289.9447,258.212);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,244.6056) --(289.9447,244.6056);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,230.9993) --(289.9447,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,299.031) --(221.913,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (235.5193,299.031) --(235.5193,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (249.1257,299.031) --(249.1257,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (262.732,299.031) --(262.732,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (276.3384,299.031) --(276.3384,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (289.9447,299.031) --(289.9447,230.9993);
\path[draw=black,fill=none,line width=1.3948bp] (221.913,299.031) --(221.913,230.9993) --(289.9447,230.9993) --(289.9447,299.031) --(221.913,299.031);
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (269.5352,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (283.1415,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (228.7161,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (242.3225,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (269.5352,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (283.1415,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (228.7161,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (242.3225,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,292.2278) circle[radius=5.1705bp];
\path[draw=none,fill=white] (322.057,299.031) --(322.057,230.9993) --(390.0887,230.9993) --(390.0887,299.031) --(322.057,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,299.031) --(390.0887,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,285.4247) --(390.0887,285.4247);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,271.8183) --(390.0887,271.8183);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,258.212) --(390.0887,258.212);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,244.6056) --(390.0887,244.6056);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,230.9993) --(390.0887,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,299.031) --(322.057,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (335.6633,299.031) --(335.6633,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (349.2697,299.031) --(349.2697,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (362.876,299.031) --(362.876,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (376.4824,299.031) --(376.4824,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (390.0887,299.031) --(390.0887,230.9993);
\path[draw=black,fill=none,line width=1.3948bp] (322.057,299.031) --(322.057,230.9993) --(390.0887,230.9993) --(390.0887,299.031) --(322.057,299.031);
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (369.6792,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (383.2856,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (328.8602,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (342.4665,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (369.6792,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (383.2856,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (328.8602,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (342.4665,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,292.2278) circle[radius=5.1705bp];
\path[draw=none,fill=white] (422.201,299.031) --(422.201,230.9993) --(490.2327,230.9993) --(490.2327,299.031) --(422.201,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,299.031) --(490.2327,299.031);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,285.4247) --(490.2327,285.4247);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,271.8183) --(490.2327,271.8183);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,258.212) --(490.2327,258.212);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,244.6056) --(490.2327,244.6056);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,230.9993) --(490.2327,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,299.031) --(422.201,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (435.8073,299.031) --(435.8073,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (449.4137,299.031) --(449.4137,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (463.02,299.031) --(463.02,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (476.6263,299.031) --(476.6263,230.9993);
\path[draw=black,fill=none,line width=0.5978bp] (490.2327,299.031) --(490.2327,230.9993);
\path[draw=black,fill=none,line width=1.3948bp] (422.201,299.031) --(422.201,230.9993) --(490.2327,230.9993) --(490.2327,299.031) --(422.201,299.031);
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (456.2168,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (469.8232,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (483.4295,237.8025) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (429.0042,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (442.6105,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,251.4088) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (456.2168,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,265.0152) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (469.8232,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (483.4295,278.6215) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (429.0042,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (442.6105,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,292.2278) circle[radius=5.1705bp];
\path[draw=black,fill=none,line width=0.398bp] (532.286,572.497) --(532.286,565.133);
\path[draw=black,fill=none,line width=0.398bp] (532.485,565.332) --(539.031,565.332);
\path[draw=black,fill=none,line width=0.398bp] (532.485,572.297) --(539.031,572.297);
\path[draw=black,fill=none,line width=0.398bp] (539.23,572.497) --(539.23,565.133);
\path[draw=black,fill=none,line width=0.398bp] (532.286,684.126) --(532.286,676.762);
\path[draw=black,fill=none,line width=0.398bp] (532.485,676.962) --(539.031,676.962);
\path[draw=black,fill=none,line width=0.398bp] (532.485,683.927) --(539.031,683.927);
\path[draw=black,fill=none,line width=0.398bp] (539.23,684.126) --(539.23,676.762);
\end{tikzpicture}}
\justified{276.753}{174.973}{58.5058}{\styleL}{Red 1147.1914}
\justified{275.601}{188.522}{60.8102}{\styleL}{Blue 1147.1914}
\justified{275.282}{202.071}{61.4557}{\styleL}{total 2294.3829}
\piece{299.03}{216.6171}{\styleI}{(a)}
\justified{126.536}{316.267}{58.5058}{\styleL}{Red 1146.4013}
\justified{125.385}{329.816}{60.8101}{\styleL}{Blue 1144.1736}
\justified{125.066}{343.365}{61.4557}{\styleL}{total 2290.5749}
\piece{148.511}{357.91}{\styleI}{(b)}
\justified{226.681}{316.267}{58.5058}{\styleL}{Red 1145.6054}
\justified{225.529}{329.816}{60.8101}{\styleL}{Blue 1148.5855}
\justified{225.21}{343.365}{61.4557}{\styleL}{total 2294.1908}
\piece{249.261}{357.91}{\styleI}{(c)}
\justified{326.825}{316.267}{58.5058}{\styleL}{Red 1148.5855}
\justified{325.673}{329.816}{60.8102}{\styleL}{Blue 1145.6054}
\justified{325.354}{343.365}{61.4557}{\styleL}{total 2294.1908}
\piece{348.799}{357.91}{\styleI}{(d)}
\justified{426.969}{316.267}{58.5058}{\styleL}{Red 1144.1736}
\justified{425.817}{329.816}{60.8102}{\styleL}{Blue 1146.4013}
\justified{425.498}{343.365}{61.4557}{\styleL}{total 2290.5749}
\piece{449.549}{357.91}{\styleI}{(e)}
\justified{72}{378.969}{44.493}{\styleD}{Figure 4:}
\justified{121.235}{378.969}{418.8079}{\styleE}{The random-slide values in the starting position (a) and after each of the four possible first moves}
\piece{72}{390.924}{\styleE}{(b),}
\piece{91.6861}{390.924}{\styleE}{(c),}
\piece{110.2563}{390.924}{\styleE}{(d),}
\justified{129.9424}{390.924}{34.5702}{\styleE}{and (e).}
\justified{169.6733}{390.924}{155.2671}{\styleE}{All four first moves lower the total,}
\justified{328.5668}{390.924}{125.3992}{\styleE}{all four first moves are legal,}
\justified{457.5923}{390.924}{82.4804}{\styleE}{and the four totals}
\justified{72}{402.879}{355.2464}{\styleE}{after the first moves average exactly 2 less than the total in the starting position.}
\piece{72}{435.498}{\styleN}{5.4}
\justified{102.6531}{435.498}{78.2109}{\styleN}{No deadlocks}
\justified{72}{456.093}{63.0219}{\styleO}{Theorem 4.}
\justified{139.999}{456.093}{400.015}{\styleJ}{In every position in which neither color is united, at least one move lowers the total}
\piece{72}{469.642}{\styleP}{r}
\piece{77.225}{469.642}{\styleI}{(}
\piece{81.467}{469.642}{\styleP}{P}
\justified{89.986}{469.642}{15.1527}{\styleI}{) +}
\piece{107.562}{469.642}{\styleP}{b}
\piece{112.2439}{469.642}{\styleI}{(}
\piece{116.4859}{469.642}{\styleP}{P}
\piece{125.0049}{469.642}{\styleI}{)}
\justified{133.1499}{469.642}{64.691}{\styleJ}{by 2 or more.}
\piece{71.9999}{491.202}{\styleJ}{Proof.}
\piece{106.1819}{491.202}{\styleI}{Let}
\piece{126.2279}{491.202}{\styleP}{P}
\justified{138.8839}{491.202}{221.4983}{\styleI}{be a position in which neither color is united.}
\piece{366.7422}{491.202}{\styleI}{Let}
\piece{386.7429}{491.202}{\styleP}{P}
\piece{393.7469}{492.838}{\styleQ}{1}
\justified{398.4789}{491.202}{31.2545}{\styleP}{\char59{} \char58{} \char58{} \char58{} \char59{} P}
\piece{429.7249}{492.979}{\styleR}{k}
\justified{438.9819}{491.202}{101.0291}{\styleI}{be the positions that}
\piece{71.9999}{504.751}{\styleI}{the}
\piece{91.6099}{504.751}{\styleP}{k}
\justified{102.0919}{504.751}{111.731}{\styleI}{possible moves lead to.}
\justified{221.1429}{504.751}{149.9238}{\styleI}{The red tiles are not united in}
\piece{375.5109}{504.751}{\styleP}{P}
\piece{384.0299}{504.751}{\styleI}{.}
\justified{394.3827}{504.751}{145.6474}{\styleI}{By the averaging equation for}
\justified{71.9999}{518.3}{92.3128}{\styleI}{Red, the average of}
\piece{167.9399}{518.3}{\styleP}{r}
\piece{173.1649}{518.3}{\styleI}{(}
\piece{177.407}{518.3}{\styleP}{P}
\piece{184.4109}{519.936}{\styleQ}{1}
\piece{189.1429}{518.3}{\styleI}{)}
\justified{193.3859}{518.3}{29.1709}{\styleP}{\char59{} \char58{} \char58{} \char58{} \char59{} r}
\piece{222.8529}{518.3}{\styleI}{(}
\piece{227.0949}{518.3}{\styleP}{P}
\piece{234.0989}{520.077}{\styleR}{k}
\justified{239.2189}{518.3}{15.2073}{\styleI}{) is}
\piece{258.0679}{518.3}{\styleP}{r}
\piece{263.2919}{518.3}{\styleI}{(}
\piece{267.5349}{518.3}{\styleP}{P}
\piece{276.054}{518.3}{\styleI}{)}
\piece{282.7209}{518.3}{\styleM}{\char0{}}
\piece{293.6299}{518.3}{\styleI}{1.}
\justified{306.9608}{518.3}{149.8146}{\styleI}{The blue tiles are not united in}
\piece{460.3889}{518.3}{\styleP}{P}
\piece{472.545}{518.3}{\styleI}{either.}
\justified{507.7267}{518.3}{32.28}{\styleI}{By the}
\justified{71.9999}{531.849}{205.9747}{\styleI}{averaging equation for Blue, the average of}
\piece{281.7149}{531.849}{\styleP}{b}
\piece{286.3959}{531.849}{\styleI}{(}
\piece{290.6389}{531.849}{\styleP}{P}
\piece{297.6429}{533.486}{\styleQ}{1}
\piece{302.3749}{531.849}{\styleI}{)}
\justified{306.6169}{531.849}{28.9308}{\styleP}{\char59{} \char58{} \char58{} \char58{} \char59{} b}
\piece{335.541}{531.849}{\styleI}{(}
\piece{339.784}{531.849}{\styleP}{P}
\piece{346.788}{533.626}{\styleR}{k}
\justified{351.907}{531.849}{15.3491}{\styleI}{) is}
\piece{371.028}{531.849}{\styleP}{b}
\piece{375.71}{531.849}{\styleI}{(}
\piece{379.952}{531.849}{\styleP}{P}
\piece{388.471}{531.849}{\styleI}{)}
\piece{395.229}{531.849}{\styleM}{\char0{}}
\piece{406.229}{531.849}{\styleI}{1.}
\justified{419.9744}{531.849}{120.0219}{\styleI}{The average of the totals}
\piece{72}{545.398}{\styleP}{r}
\piece{77.225}{545.398}{\styleI}{(}
\piece{81.467}{545.398}{\styleP}{P}
\piece{88.471}{547.035}{\styleR}{i}
\justified{91.852}{545.398}{15.3164}{\styleI}{) +}
\piece{109.756}{545.398}{\styleP}{b}
\piece{114.437}{545.398}{\styleI}{(}
\piece{118.68}{545.398}{\styleP}{P}
\piece{125.684}{547.035}{\styleR}{i}
\justified{129.065}{545.398}{157.0801}{\styleI}{) is the sum of the two averages,}
\piece{290.093}{545.398}{\styleP}{r}
\piece{295.318}{545.398}{\styleI}{(}
\piece{299.56}{545.398}{\styleP}{P}
\justified{308.079}{545.398}{15.3164}{\styleI}{) +}
\piece{325.982}{545.398}{\styleP}{b}
\piece{330.664}{545.398}{\styleI}{(}
\piece{334.907}{545.398}{\styleP}{P}
\piece{343.426}{545.398}{\styleI}{)}
\piece{350.256}{545.398}{\styleM}{\char0{}}
\piece{361.329}{545.398}{\styleI}{2.}
\justified{375.4017}{545.398}{73.2546}{\styleI}{In any average,}
\justified{452.6054}{545.398}{87.4037}{\styleI}{at least one of the}
\justified{72}{558.948}{227.411}{\styleI}{numbers being averaged is at most the average.}
\justified{304.4619}{558.948}{119.542}{\styleI}{At least one of the totals}
\piece{427.702}{558.948}{\styleP}{r}
\piece{432.926}{558.948}{\styleI}{(}
\piece{437.169}{558.948}{\styleP}{P}
\piece{444.172}{560.584}{\styleR}{i}
\justified{447.554}{558.948}{15.1964}{\styleI}{) +}
\piece{465.218}{558.948}{\styleP}{b}
\piece{469.9}{558.948}{\styleI}{(}
\piece{474.142}{558.948}{\styleP}{P}
\piece{481.146}{560.584}{\styleR}{i}
\justified{484.527}{558.948}{55.4618}{\styleI}{) is at most}
\piece{72}{572.497}{\styleP}{r}
\piece{77.225}{572.497}{\styleI}{(}
\piece{81.467}{572.497}{\styleP}{P}
\justified{89.986}{572.497}{15.1527}{\styleI}{) +}
\piece{107.562}{572.497}{\styleP}{b}
\piece{112.244}{572.497}{\styleI}{(}
\piece{116.486}{572.497}{\styleP}{P}
\piece{125.005}{572.497}{\styleI}{)}
\piece{131.672}{572.497}{\styleM}{\char0{}}
\justified{142.581}{572.497}{300.8512}{\styleI}{2, and the move to that position lowers the total by 2 or more.}
\justified{72}{594.821}{65.6619}{\styleO}{Corollary 5.}
\justified{142.584}{594.821}{397.4404}{\styleJ}{Under the Unitile rule, no position is a deadlock, and every game ends in a win for}
\justified{72}{608.37}{88.2437}{\styleJ}{one of the players.}
\piece{72}{629.93}{\styleJ}{Proof.}
\justified{106.182}{629.93}{73.8219}{\styleI}{By Theorem 4,}
\justified{184.9784}{629.93}{316.2874}{\styleI}{every position in which neither color is united has a legal move,}
\justified{506.2295}{629.93}{33.8072}{\styleI}{and no}
\justified{72}{643.479}{106.5383}{\styleI}{position is a deadlock.}
\justified{183.731}{643.479}{356.291}{\styleI}{Every legal move either unites a color, which ends the game, or lowers the}
\piece{72}{657.028}{\styleI}{total.}
\justified{102.1746}{657.028}{136.5274}{\styleI}{As long as the game goes on,}
\justified{242.0074}{657.028}{118.2874}{\styleI}{the total keeps dropping,}
\justified{363.6111}{657.028}{152.9238}{\styleI}{and no position can occur twice.}
\piece{521.2476}{657.028}{\styleI}{The}
\justified{72}{670.577}{163.5929}{\styleI}{board has finitely many positions.}
\justified{241.3638}{670.577}{298.7019}{\styleI}{A game that went on forever would have to repeat a position.}
\justified{72}{684.126}{106.9092}{\styleI}{Every game must end.}
\justified{183.7637}{684.126}{321.7966}{\styleI}{The last move of every game unites a color and decides the winner.}
\justified{88.936}{706.451}{114.8292}{\styleI}{In the starting position,}
\justified{207.7034}{706.451}{106.2328}{\styleI}{the total is 2294.3829.}
\justified{319.4998}{706.451}{220.5494}{\styleI}{Two of the four first moves lower the total by}
\piece{72}{720}{\styleI}{3.81,}
\justified{98.52}{720}{168.7093}{\styleI}{and the other two lower it by 0.19.}
\justified{273.1748}{720}{266.8693}{\styleI}{The four totals after the first moves average 2292.3829,}
\piece{303.273}{749.888}{\styleI}{6}
\put(72,-65.225){\hypertarget{reffigure.caption.5}{}}
\put(72,-421.551){\hypertarget{refsubsection.5.4}{}}
\put(72,-442.544){\hypertarget{reftheorem.4}{}}
\put(72,-581.272){\hypertarget{reftheorem.5}{}}
\put(123.374,-633.047){\hyperlink{reftheorem.4}{\phantom{\rule{54.605bp}{11.689bp}}}}
\put(72,0){\pdfbookmark[2]{No deadlocks}{toc8}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\put(0,0){\begin{tikzpicture}[overlay,x=1bp,y=-1bp]
\path[draw=none,fill=white] (263.48,252.121) --(263.48,167.0797) --(348.5213,167.0797) --(348.5213,252.121) --(263.48,252.121);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,252.121) --(348.5213,252.121);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,235.1127) --(348.5213,235.1127);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,218.1045) --(348.5213,218.1045);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,201.0962) --(348.5213,201.0962);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,184.088) --(348.5213,184.088);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,167.0797) --(348.5213,167.0797);
\path[draw=black,fill=none,line width=0.5978bp] (263.48,252.121) --(263.48,167.0797);
\path[draw=black,fill=none,line width=0.5978bp] (280.4883,252.121) --(280.4883,167.0797);
\path[draw=black,fill=none,line width=0.5978bp] (297.4965,252.121) --(297.4965,167.0797);
\path[draw=black,fill=none,line width=0.5978bp] (314.5048,252.121) --(314.5048,167.0797);
\path[draw=black,fill=none,line width=0.5978bp] (331.513,252.121) --(331.513,167.0797);
\path[draw=black,fill=none,line width=0.5978bp] (348.5213,252.121) --(348.5213,167.0797);
\path[draw=black,fill=none,line width=1.3948bp] (263.48,252.121) --(263.48,167.0797) --(348.5213,167.0797) --(348.5213,252.121) --(263.48,252.121);
\path[draw=black,fill=shadeA,line width=1.0959bp] (271.9841,175.5838) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (288.9924,175.5838) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (306.0006,175.5838) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (323.0089,175.5838) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (340.0172,175.5838) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (271.9841,192.5921) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (288.9924,192.5921) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (323.0089,192.5921) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (340.0172,192.5921) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (271.9841,209.6003) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (288.9924,209.6003) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (306.0006,209.6003) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (323.0089,209.6003) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (340.0172,209.6003) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (271.9841,226.6086) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (288.9924,226.6086) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (306.0006,226.6086) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (323.0089,226.6086) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (340.0172,226.6086) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (271.9841,243.6169) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (288.9924,243.6169) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (306.0006,243.6169) circle[radius=6.4632bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (323.0089,243.6169) circle[radius=6.4632bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (340.0172,243.6169) circle[radius=6.4632bp];
\path[draw=white,fill=none,line width=3.3873bp] (306.0006,179.3257) --(306.0006,184.5558);
\path[draw=white,fill=white,line width=1.2189bp] (306.0006,188.1833) ..controls (306.1484,187.7379) and (306.9858,185.7797)..(307.8972,184.5558) --(304.1041,184.5558) ..controls (305.0154,185.7797) and (305.8529,187.7379)..(306.0006,188.1833);
\path[draw=shadeC,fill=none,line width=1.6937bp] (306.0006,179.3257) --(306.0006,185.1937);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (306.0006,188.0757) ..controls (306.119,187.7218) and (306.79,186.166)..(307.5202,185.1937) --(304.4811,185.1937) ..controls (305.2113,186.166) and (305.8822,187.7218)..(306.0006,188.0757);
\path[draw=white,fill=none,line width=3.3873bp] (292.7342,192.5921) --(297.9644,192.5921);
\path[draw=white,fill=white,line width=1.2189bp] (301.5919,192.5921) ..controls (301.1464,192.4443) and (299.1882,191.6069)..(297.9644,190.6955) --(297.9644,194.4886) ..controls (299.1882,193.5773) and (301.1464,192.7399)..(301.5919,192.5921);
\path[draw=shadeC,fill=none,line width=1.6937bp] (292.7342,192.5921) --(298.6022,192.5921);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (301.4843,192.5921) ..controls (301.1303,192.4737) and (299.5746,191.8027)..(298.6022,191.0725) --(298.6022,194.1116) ..controls (299.5746,193.3815) and (301.1303,192.7105)..(301.4843,192.5921);
\path[draw=white,fill=none,line width=3.3873bp] (319.2671,192.5921) --(314.0369,192.5921);
\path[draw=white,fill=white,line width=1.2189bp] (310.4094,192.5921) ..controls (310.8549,192.7399) and (312.813,193.5773)..(314.0369,194.4886) --(314.0369,190.6955) ..controls (312.813,191.6069) and (310.8549,192.4443)..(310.4094,192.5921);
\path[draw=shadeC,fill=none,line width=1.6937bp] (319.2671,192.5921) --(313.3991,192.5921);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (310.5171,192.5921) ..controls (310.871,192.7105) and (312.4267,193.3815)..(313.3991,194.1116) --(313.3991,191.0725) ..controls (312.4267,191.8027) and (310.871,192.4737)..(310.5171,192.5921);
\path[draw=white,fill=none,line width=3.3873bp] (306.0006,205.8585) --(306.0006,200.6283);
\path[draw=white,fill=white,line width=1.2189bp] (306.0006,197.0008) ..controls (305.8529,197.4463) and (305.0154,199.4045)..(304.1041,200.6283) --(307.8972,200.6283) ..controls (306.9858,199.4045) and (306.1484,197.4463)..(306.0006,197.0008);
\path[draw=shadeC,fill=none,line width=1.6937bp] (306.0006,205.8585) --(306.0006,199.9905);
\path[draw=shadeC,fill=shadeC,line width=0.9638bp] (306.0006,197.1085) ..controls (305.8822,197.4624) and (305.2113,199.0182)..(304.4811,199.9905) --(307.5202,199.9905) ..controls (306.79,199.0182) and (306.119,197.4624)..(306.0006,197.1085);
\path[draw=none,fill=white] (121.768,393.415) --(121.768,325.3833) --(189.7997,325.3833) --(189.7997,393.415) --(121.768,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,393.415) --(189.7997,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,379.8087) --(189.7997,379.8087);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,366.2023) --(189.7997,366.2023);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,352.596) --(189.7997,352.596);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,338.9896) --(189.7997,338.9896);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,325.3833) --(189.7997,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (121.768,393.415) --(121.768,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (135.3743,393.415) --(135.3743,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (148.9807,393.415) --(148.9807,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (162.587,393.415) --(162.587,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (176.1934,393.415) --(176.1934,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (189.7997,393.415) --(189.7997,325.3833);
\path[draw=black,fill=none,line width=1.3948bp] (121.768,393.415) --(121.768,325.3833) --(189.7997,325.3833) --(189.7997,393.415) --(121.768,393.415);
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (169.3902,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (182.9965,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (128.5712,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (142.1775,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (155.7838,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (128.5712,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (142.1775,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (155.7838,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (169.3902,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (182.9965,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (128.5712,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (142.1775,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (155.7838,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (169.3902,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (182.9965,386.6118) circle[radius=5.1705bp];
\path[draw=none,fill=white] (221.913,393.415) --(221.913,325.3833) --(289.9447,325.3833) --(289.9447,393.415) --(221.913,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,393.415) --(289.9447,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,379.8087) --(289.9447,379.8087);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,366.2023) --(289.9447,366.2023);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,352.596) --(289.9447,352.596);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,338.9896) --(289.9447,338.9896);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,325.3833) --(289.9447,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (221.913,393.415) --(221.913,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (235.5193,393.415) --(235.5193,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (249.1257,393.415) --(249.1257,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (262.732,393.415) --(262.732,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (276.3384,393.415) --(276.3384,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (289.9447,393.415) --(289.9447,325.3833);
\path[draw=black,fill=none,line width=1.3948bp] (221.913,393.415) --(221.913,325.3833) --(289.9447,325.3833) --(289.9447,393.415) --(221.913,393.415);
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (269.5352,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (283.1415,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (228.7161,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (228.7161,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (242.3225,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (255.9288,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (269.5352,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (283.1415,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (228.7161,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (242.3225,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (255.9288,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (269.5352,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (283.1415,386.6118) circle[radius=5.1705bp];
\path[draw=none,fill=white] (322.057,393.415) --(322.057,325.3833) --(390.0887,325.3833) --(390.0887,393.415) --(322.057,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,393.415) --(390.0887,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,379.8087) --(390.0887,379.8087);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,366.2023) --(390.0887,366.2023);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,352.596) --(390.0887,352.596);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,338.9896) --(390.0887,338.9896);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,325.3833) --(390.0887,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (322.057,393.415) --(322.057,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (335.6633,393.415) --(335.6633,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (349.2697,393.415) --(349.2697,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (362.876,393.415) --(362.876,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (376.4824,393.415) --(376.4824,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (390.0887,393.415) --(390.0887,325.3833);
\path[draw=black,fill=none,line width=1.3948bp] (322.057,393.415) --(322.057,325.3833) --(390.0887,325.3833) --(390.0887,393.415) --(322.057,393.415);
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (369.6792,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (383.2856,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (328.8602,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (342.4665,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (328.8602,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (342.4665,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (356.0728,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (369.6792,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (383.2856,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (328.8602,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (342.4665,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (356.0728,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (369.6792,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (383.2856,386.6118) circle[radius=5.1705bp];
\path[draw=none,fill=white] (422.201,393.415) --(422.201,325.3833) --(490.2327,325.3833) --(490.2327,393.415) --(422.201,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,393.415) --(490.2327,393.415);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,379.8087) --(490.2327,379.8087);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,366.2023) --(490.2327,366.2023);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,352.596) --(490.2327,352.596);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,338.9896) --(490.2327,338.9896);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,325.3833) --(490.2327,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (422.201,393.415) --(422.201,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (435.8073,393.415) --(435.8073,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (449.4137,393.415) --(449.4137,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (463.02,393.415) --(463.02,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (476.6263,393.415) --(476.6263,325.3833);
\path[draw=black,fill=none,line width=0.5978bp] (490.2327,393.415) --(490.2327,325.3833);
\path[draw=black,fill=none,line width=1.3948bp] (422.201,393.415) --(422.201,325.3833) --(490.2327,325.3833) --(490.2327,393.415) --(422.201,393.415);
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (456.2168,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (469.8232,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (483.4295,332.1865) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (429.0042,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (442.6105,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,345.7928) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,359.3992) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (429.0042,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (442.6105,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (456.2168,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (469.8232,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (483.4295,373.0055) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (429.0042,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (442.6105,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (456.2168,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeA,line width=1.0959bp] (469.8232,386.6118) circle[radius=5.1705bp];
\path[draw=black,fill=shadeB,line width=1.0959bp] (483.4295,386.6118) circle[radius=5.1705bp];
\end{tikzpicture}}
\justified{72}{82.959}{177.1965}{\styleI}{exactly 2 less than the starting total.}
\justified{88.936}{96.508}{451.1239}{\styleI}{Figure 5 shows the position after the first move of Figure 4(b), in which the red tile above the}
\justified{72}{110.057}{84.8837}{\styleI}{bubble slid down.}
\justified{163.0037}{110.057}{180.2401}{\styleI}{The bubble again has four neighbors.}
\justified{349.3639}{110.057}{190.7129}{\styleI}{Three of the four moves lower the total}
\justified{72}{123.606}{66.3601}{\styleI}{and are legal.}
\justified{146.3237}{123.606}{218.2147}{\styleI}{The fourth move slides the red tile back up.}
\justified{372.502}{123.606}{167.5528}{\styleI}{That move returns to the starting}
\piece{72}{137.156}{\styleI}{position,}
\justified{117.84}{137.156}{76.0473}{\styleI}{raises the total,}
\justified{198.7419}{137.156}{79.3746}{\styleI}{and is not legal.}
\justified{285.8947}{137.156}{130.0146}{\styleI}{Red's values in panels (b),}
\piece{420.7639}{137.156}{\styleI}{(c),}
\piece{441.9821}{137.156}{\styleI}{(d),}
\justified{464.433}{137.156}{75.6218}{\styleI}{and (e) average}
\justified{72}{150.705}{389.8803}{\styleI}{exactly 1 less than Red's value in panel (a), and the same holds for Blue's values.}
\justified{276.753}{269.357}{58.5058}{\styleL}{Red 1146.4013}
\justified{275.601}{282.906}{60.8102}{\styleL}{Blue 1144.1736}
\justified{275.282}{296.455}{61.4557}{\styleL}{total 2290.5749}
\piece{299.03}{311}{\styleI}{(a)}
\justified{126.536}{410.65}{58.5058}{\styleL}{Red 1145.2379}
\justified{125.385}{424.199}{60.8101}{\styleL}{Blue 1142.5025}
\justified{125.066}{437.749}{61.4557}{\styleL}{total 2287.7404}
\piece{148.511}{452.294}{\styleI}{(b)}
\justified{226.681}{410.65}{58.5058}{\styleL}{Red 1148.0363}
\justified{225.529}{424.199}{60.8101}{\styleL}{Blue 1139.5305}
\justified{225.21}{437.749}{61.4557}{\styleL}{total 2287.5668}
\piece{249.261}{452.294}{\styleI}{(c)}
\justified{326.825}{410.65}{58.5058}{\styleL}{Red 1141.1397}
\justified{325.673}{424.199}{60.8102}{\styleL}{Blue 1143.4700}
\justified{325.354}{437.749}{61.4557}{\styleL}{total 2284.6097}
\piece{348.799}{452.294}{\styleI}{(d)}
\justified{426.969}{410.65}{58.5058}{\styleL}{Red 1147.1914}
\justified{425.817}{424.199}{60.8102}{\styleL}{Blue 1147.1914}
\justified{425.498}{437.749}{61.4557}{\styleL}{total 2294.3829}
\piece{449.549}{452.294}{\styleI}{(e)}
\justified{72}{473.352}{45.3099}{\styleD}{Figure 5:}
\justified{122.661}{473.352}{69.7183}{\styleE}{One move later.}
\justified{197.1414}{473.352}{342.9226}{\styleE}{In (a), from the starting position, the red tile above the bubble has slid down.}
\justified{72}{485.308}{76.8615}{\styleE}{The moves of (b),}
\piece{151.9996}{485.308}{\styleE}{(c),}
\justified{170.0918}{485.308}{160.1089}{\styleE}{and (d) lower the total and are legal.}
\justified{334.5543}{485.308}{186.2906}{\styleE}{The move of (e) slides the red tile back up,}
\piece{523.9832}{485.308}{\styleE}{and}
\justified{72}{497.263}{210.3304}{\styleE}{the position of (e) is again the starting position.}
\justified{286.7538}{497.263}{211.0775}{\styleE}{The move of (e) raises the total and is not legal.}
\justified{88.936}{526.354}{364.1348}{\styleI}{The random-slide function succeeds where the fewest-slides function failed.}
\justified{460.3253}{526.354}{79.7019}{\styleI}{In about 40\% of}
\justified{72}{539.903}{44.171}{\styleI}{all slides,}
\justified{120.3164}{539.903}{194.7056}{\styleI}{one color's fewest-slides value rises by 1,}
\justified{319.1674}{539.903}{220.8219}{\styleI}{the other color's fewest-slides value falls by 1,}
\justified{72}{553.452}{138.251}{\styleI}{and the total stays the same.}
\justified{215.051}{553.452}{250.582}{\styleI}{The random-slide values change by uneven amounts.}
\justified{470.433}{553.452}{69.6}{\styleI}{In Figure 5(c),}
\justified{72}{567.001}{171.9711}{\styleI}{Blue's value drops by more than 4.6,}
\justified{247.1347}{567.001}{177.2837}{\styleI}{and Red's value rises by less than 1.7.}
\justified{429.0656}{567.001}{110.9891}{\styleI}{The averaging equation}
\justified{72}{580.551}{468.044}{\styleI}{guarantees that, in every position, one color's drop outweighs the other color's rise for at least one}
\piece{72}{594.1}{\styleI}{move.}
\piece{72}{623.313}{\styleN}{5.5}
\justified{102.6531}{623.313}{129.152}{\styleN}{Computing the values}
\justified{72}{643.907}{468.0658}{\styleI}{A computer finds the values by solving all of the averaging equations together, not by sliding tiles}
\justified{72}{657.456}{52.5273}{\styleI}{at random.}
\justified{129.2946}{657.456}{146.6837}{\styleI}{The values are computed once,}
\justified{279.4256}{657.456}{53.4}{\styleI}{in advance,}
\justified{336.262}{657.456}{101.5637}{\styleI}{and stored in a table.}
\justified{442.593}{657.456}{97.44}{\styleI}{Every game uses the}
\justified{72}{671.006}{53.9891}{\styleI}{same table.}
\justified{88.936}{684.555}{52.7892}{\styleI}{As a check,}
\justified{144.8888}{684.555}{269.4547}{\styleI}{the computer also tested Theorem 4 position by position.}
\justified{418.9908}{684.555}{121.0254}{\styleI}{The board has 64,087,986}
\justified{72}{698.104}{196.5165}{\styleI}{positions in which neither color is united.}
\justified{273.2947}{698.104}{266.7493}{\styleI}{Every one of these positions has at least one legal move.}
\justified{72}{711.653}{306.1967}{\styleI}{The programs used for this paper are available from the author.}
\piece{303.2729}{749.8879}{\styleI}{7}
\put(72,-159.609){\hypertarget{reffigure.caption.6}{}}
\put(72,-609.365){\hypertarget{refsubsection.5.5}{}}
\put(87.94,-100.232){\hyperlink{reffigure.caption.6}{\phantom{\rule{41.908bp}{12.902bp}}}}
\put(331.216,-100.232){\hyperlink{reffigure.caption.5}{\phantom{\rule{56.454bp}{12.902bp}}}}
\put(482.905,-557.176){\hyperlink{reffigure.caption.6}{\phantom{\rule{55.061bp}{12.902bp}}}}
\put(262.859,-687.672){\hyperlink{reftheorem.4}{\phantom{\rule{52.938bp}{11.689bp}}}}
\put(72,0){\pdfbookmark[2]{Computing the values}{toc9}}
\end{picture}\par

\newpage
\noindent\begin{picture}(612,0)%
\piece{72}{82.959}{\styleH}{6}
\piece{96.2164}{82.959}{\styleH}{Discussion}
\justified{72}{107.311}{268.9748}{\styleI}{The proof of Theorem 4 uses nothing special about the 5}
\piece{340.956}{107.311}{\styleM}{\char2{}}
\justified{349.441}{107.311}{39.3709}{\styleI}{5 board.}
\justified{393.5356}{107.311}{146.5091}{\styleI}{The proof works on any board,}
\justified{72}{120.86}{453.742}{\styleI}{with any numbers of red and blue tiles, on which each color can be united from every position.}
\justified{88.936}{134.409}{121.4837}{\styleI}{Unitile is played on the 5}
\piece{210.401}{134.409}{\styleM}{\char2{}}
\justified{218.886}{134.409}{123.9274}{\styleI}{5 board for other reasons.}
\justified{348.1479}{134.409}{191.9019}{\styleI}{A square board with an even number of}
\justified{72}{147.959}{228.5129}{\styleI}{rows leaves an odd number of cells for the tiles.}
\justified{305.8692}{147.959}{83.0292}{\styleI}{On such a board,}
\justified{392.7494}{147.959}{147.2946}{\styleI}{the two colors cannot have the}
\justified{72}{161.508}{104.3892}{\styleI}{same number of tiles.}
\justified{183.6546}{161.508}{28.6909}{\styleI}{The 3}
\piece{212.343}{161.508}{\styleM}{\char2{}}
\justified{220.828}{161.508}{218.8693}{\styleI}{3 board is too small for an interesting game.}
\justified{446.9627}{161.508}{44.051}{\styleI}{On the 7}
\piece{490.981}{161.508}{\styleM}{\char2{}}
\justified{499.466}{161.508}{40.549}{\styleI}{7 board,}
\justified{72}{175.057}{83.3891}{\styleI}{there are about 1}
\piece{155.376}{175.057}{\styleP}{\char58{}}
\piece{158.406}{175.057}{\styleI}{6}
\piece{166.416}{175.057}{\styleM}{\char2{}}
\piece{177.455}{175.057}{\styleI}{10}
\piece{188.364}{171.098}{\styleQ}{15}
\piece{201.163}{175.057}{\styleI}{positions.}
\justified{251.8794}{175.057}{288.1748}{\styleI}{Computing their values is far beyond the computer used for}
\justified{72}{188.606}{51.3164}{\styleI}{this paper.}
\justified{88.936}{202.155}{206.3238}{\styleI}{The values cannot be worked out by hand.}
\justified{301.0853}{202.155}{238.9528}{\styleI}{A program can show the players which moves are}
\piece{72}{215.705}{\styleI}{legal.}
\justified{101.6945}{215.705}{189.3492}{\styleI}{The players choose among those moves.}
\justified{88.936}{229.254}{127.811}{\styleI}{An open question remains.}
\justified{221.6561}{229.254}{318.4148}{\styleI}{Is there a function that a player can compute in his head and that}
\justified{72}{242.803}{118.6583}{\styleI}{still leaves no deadlocks?}
\piece{72}{277.175}{\styleH}{References}
\piece{72}{301.527}{\styleI}{[1]}
\justified{88.9745}{301.527}{59.531}{\styleI}{J. R. Norris,}
\justified{152.121}{301.527}{72.3819}{\styleJ}{Markov Chains}
\justified{224.49}{301.527}{229.8656}{\styleI}{, Cambridge University Press, Cambridge, 1997.}
\piece{303.273}{749.8881}{\styleI}{8}
\put(72,-283.495){\hypertarget{refcite.norris}{}}
\put(72,-259.242){\hypertarget{refsection*.7}{}}
\put(72,-72){\hypertarget{refsection.6}{}}
\put(133.254,-110.429){\hyperlink{reftheorem.4}{\phantom{\rule{53.167bp}{11.69bp}}}}
\put(72,0){\pdfbookmark[1]{Discussion}{toc10}}
\end{picture}\par
\end{document}